\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=1.7cm,right=1.7cm,top=2.2cm,bottom=2.2cm]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\inj}{\operatorname{inj}}
\newcommand{\logit}{\operatorname{logit}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\law}{\mathcal{L}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ct}[1]{\mathring{#1}}
\newcommand{\ff}[2]{#1^{\underline{#2}}}

\title{Attraction and repulsion in exponential random graphs:\\ a conditional central limit theorem}
\author{Giovanni Rossi\\ Independent researcher\thanks{Email: \texttt{roxyjean@gmail.com}. ORCID: \texttt{0000-0001-5215-4325}.}}
\date{\today}

\begin{document}
\relpenalty=10000
\binoppenalty=10000
\emergencystretch=3em
\maketitle

\begin{abstract}
We study dense exponential random graph models in the absolute Dobrushin region, with attractive and repulsive terms (coefficients of either sign) and with model subgraphs that need not be connected. We prove that the number of two-stars (wedges, or paths $P_3$), conditioned on the number of edges, is asymptotically normal with an explicit centre and scale, with Wasserstein error $O(n^{-1/2+\eps})$, uniformly over edge counts in a window of width of order $n$ around the mean. Earlier conditional results assumed that all coefficients except that of the edges are nonnegative. The proof uses an exchangeable pair on the set of graphs with a given number of edges, which deletes one edge and inserts another by two heat-bath decisions; its error terms are bounded under the unconditioned law and then transferred. Along the way we prove a local limit theorem for the edge count with error $O(n^{-3/2})$, and we identify the limits, with their signs, of the edge covariances and of the first correction to the mean edge density. Consequences include a central limit theorem for the degree variance and the asymptotic power of the conditional two-star test. We also extend the conditional theorem to perturbations of either sign that vanish as $n\to\infty$ around a subcritical model with nonnegative coefficients. Exact enumeration and simulations agree with the predicted constants.
\end{abstract}


\vspace{0.5em}

\section{Introduction}\label{sec:intro}

An exponential random graph model (ERGM) on the vertex set $[n]=\{1,\dots,n\}$ gives a simple graph $y$ the probability
\begin{equation}\label{eq:model}
 \mu(y)=\frac{1}{Z_n}\exp\Big(n^2\sum_{i=1}^k\beta_i\,t(H_i,y)\Big),
\end{equation}
where $Z_n$ is the normalizing constant (the partition function)
\[
 Z_n=\sum_{x\in\{0,1\}^{\binom{[n]}2}}\exp\Big(n^2\sum_{i=1}^k\beta_i\,t(H_i,x)\Big),
\]
the sum running over all $2^{\binom n2}$ simple graphs $x$ on $[n]$, $H_1=K_2$ is a single edge, $H_2,\dots,H_k$ are fixed finite simple graphs, pairwise non-isomorphic, each with at least two edges and no isolated vertices, and $t(H,y)$ is the density of injective homomorphisms of $H$ into $y$. Precisely, for a graph $H$ with $v(H)$ vertices and $e(H)$ edges, let $\inj(H,y)$ be the number of injective maps from the vertices of $H$ to $[n]$ that send edges of $H$ to edges of $y$; then $t(H,y)=\inj(H,y)/n^{v(H)}\in[0,1]$. A positive coefficient $\beta_i$ favours copies of $H_i$ (a ferromagnetic, or attractive, term). A negative coefficient penalizes them (an antiferromagnetic, or repulsive, term). The Markov graphs of Frank and Strauss \cite{FS86} are early examples, and models of this kind are a standard tool in the statistics of networks \cite{WP96}. Early mathematical studies of the dense regime are those of Bhamidi, Bresler and Sly \cite{BBS11} and of Chatterjee and Diaconis \cite{CD13}.

When all of $\beta_2,\dots,\beta_k$ are nonnegative and the model is subcritical (its mean-field equation has a unique solution, which is stable; see Section~\ref{sec:setting}), a sample from~\eqref{eq:model} looks like an Erd\H{o}s--R\'enyi graph whose edge probability $p$ equals the mean-field solution $\rho$, and its fluctuations are well understood: concentration of measure (\cite{GN}, for positive coefficients), normal approximation for the edge count and for subgraph counts \cite{FLSZ,Win25} and for the degree of a vertex \cite{Win25}, and a conditional central limit theorem for the number of two-stars given the number of edges \cite{FLSW}. A two-star is a copy of $K_{1,2}$, that is, two edges with a common endvertex; it is also called a wedge, or a path $P_3$.

Conditioning on the number $M$ of edges is natural in statistics. The law of $y$ given $M=m$ does not depend on $\beta_1$, so inference about $\beta_2,\dots,\beta_k$, such as a conditional test of the Erd\H{o}s--R\'enyi hypothesis \cite{BN18} or a conditional likelihood, uses this law. Fang, Liu, Su and Wang \cite{FLSW} proved that in the subcritical ferromagnetic case the number $W$ of two-stars given $M=m$ is asymptotically normal, with an explicit centre and scale and a Wasserstein error $O(n^{-1/2+\eps})$, together with a local limit theorem for $M$ at rate $n^{-9/8}$. They also conjecture a conditional central limit theorem for the counts of general subgraphs, with a variance that is positive when the subgraph contains a two-star. Their proof uses positive association, a property that is guaranteed when $\beta_2,\dots,\beta_k$ are nonnegative but can fail for coefficients of either sign. Fang, Liu and Wang \cite{FLW} list quantitative conditional central limit theorems proved directly under the fixed-edge measure among the open problems.

For coefficients of either sign, a natural high-temperature condition is the absolute Dobrushin condition
\begin{equation}\label{eq:dobrushin}
 \alpha(\beta):=\frac12\sum_{i=2}^k|\beta_i|\,e(H_i)\big(e(H_i)-1\big)<1 .
\end{equation}
Here $\alpha(\beta)$ depends only on $\beta_2,\dots,\beta_k$ and on the numbers of edges of $H_2,\dots,H_k$; it does not depend on $\beta_1$, on $n$, or on the shape of the $H_i$. Since $\frac12e(H_i)\big(e(H_i)-1\big)=\binom{e(H_i)}2$ is the number of pairs of edges of $H_i$, the quantity $\alpha(\beta)=\sum_{i\ge2}\binom{e(H_i)}2|\beta_i|$ is a weighted $\ell^1$ norm of $(\beta_2,\dots,\beta_k)$. For $k\ge2$ it takes every value in $[0,\infty)$, and it vanishes exactly for the Erd\H{o}s--R\'enyi model $\beta_2=\dots=\beta_k=0$, and the set where $\alpha<1$ is the open unit ball of this norm, a cross-polytope around the origin. Two basic examples have $k=2$, that is, a single graph $H_2$ besides the edge $H_1=K_2$ (equivalently, $\beta_i=0$ for all $i>2$). In the \emph{two-star model} $H_2=K_{1,2}$, and in the \emph{edge--triangle model} $H_2=K_3$. Let $M(y)$, $W(y)$ and $N_{K_3}(y)$ be the numbers of edges, two-stars and triangles of $y$. Each copy of $H$ in $y$ is counted $|\mathrm{Aut}\,H|$ times by $\inj(H,y)$, where $|\mathrm{Aut}\,H|$ is the number of automorphisms of $H$, so $\inj(K_2,y)=2M(y)$, $\inj(K_{1,2},y)=2W(y)$ and $\inj(K_3,y)=6N_{K_3}(y)$. The exponent in~\eqref{eq:model} is therefore
\begin{align*}
	&2\beta_1M(y)+\frac{2\beta_2}{n}\,W(y) &&\text{for the two-star model } (H_2=K_{1,2}),\\
	&2\beta_1M(y)+\frac{6\beta_2}{n}\,N_{K_3}(y) &&\text{for the edge--triangle model } (H_2=K_3).
\end{align*}
Since $e(K_{1,2})=2$ and $e(K_3)=3$, we have $\alpha=|\beta_2|$ in the first case and $\alpha=3|\beta_2|$ in the second. The meaning of $\alpha$ is that of Dobrushin's condition: it bounds the total influence of all other pairs on the conditional edge probability of one pair, and of one pair on all the others (Lemma~\ref{lem:influence}), and it bounds the slope of the mean-field map, $|\varphi'|\le\alpha$ (Section~\ref{sec:setting}). Under~\eqref{eq:dobrushin} the influence of one edge does not propagate: the mean-field equation has a unique solution, the covariance of two edges is at most of order $1/n$ if they share a vertex and $1/n^2$ if they do not (Lemma~\ref{lem:cov}), and the spectral gap of the Glauber dynamics is at least $(1-\alpha)/N$, that is, every eigenvalue of its transition matrix other than the simple eigenvalue $1$ has absolute value at most $1-(1-\alpha)/N$ (Proposition~\ref{prop:poincare}). The condition is sufficient but not necessary: subcritical ferromagnetic models can have $\alpha\ge1$ (Theorem~\ref{th:vanishing}).

Under~\eqref{eq:dobrushin}, Reinert and Ross \cite[Theorem~1.7]{RR19} compared the model with the Erd\H{o}s--R\'enyi graph of density $\rho$, Sambale and Sinulis \cite{SS} proved logarithmic Sobolev and concentration inequalities when the $H_i$ are connected, and Liu, Liu and Lu \cite{LLL} proved normal approximation with error $O(1/n)$ for the edge count and for subgraph counts. For the edge--triangle model, Bianchi, Collet and Magnanini \cite{BCM24} proved a central limit theorem for the edge count, and Magnanini and Passuello \cite{MP25} proved one for triangles in a variant of the model; both parameter ranges include negative triangle coefficients. To our knowledge, no conditional central limit theorem for the number of two-stars in the dense models~\eqref{eq:model} was known that allows $\beta_2,\dots,\beta_k$ of either sign.

\paragraph{Results.} Let $\cD$ be the set of coefficient vectors $(\beta_2,\dots,\beta_k)$ that satisfy~\eqref{eq:dobrushin}. Uniformly for $\beta_1$ in compact sets and $(\beta_2,\dots,\beta_k)$ in compact subsets of $\cD$, for any signs and with disconnected $H_i$ allowed, we prove the following.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Given $M=m$, with $|m-N\rho|\le Kn$ and $N=\binom n2$, the two-star count is asymptotically normal with an explicit centre and scale, with Wasserstein error $O(n^{-1/2+\eps})$ (Theorem~\ref{th:cclt}). In the ferromagnetic case the centre and the scale are those of \cite{FLSW}.
\item The edge count satisfies a local limit theorem with error $O(n^{-3/2})$, while its point probabilities near the mean are of order $1/n$ (Theorem~\ref{th:edges}).
\item The covariance of two edges is $q(\tau-1)/n$ if they share a vertex and $2q\{1/d-1-2(\tau-1)\}/n^2$ if they do not, up to smaller terms, and the first correction to the mean edge density is explicit (Proposition~\ref{prop:constants}). Here $q$, $\tau$ and $d$ are given in Section~\ref{sec:setting} and are evaluated at the density $\rho$; the signs of these constants depend on the signs of the coefficients. For subcritical ferromagnetic models the first correction to the mean was studied in \cite{FLSW} and \cite{Win26}; see the discussion after Proposition~\ref{prop:constants}.
\item The degree variance satisfies a central limit theorem, which yields an estimator of a combination of the coefficients at rate $n^{-1/2}$, and the conditional two-star test has an explicit asymptotic power (Corollaries~\ref{cor:degree} and~\ref{cor:test}).
\item The conditional theorem extends to vanishing perturbations of either sign of a subcritical ferromagnetic model (Theorem~\ref{th:vanishing}). When every $H_i$ has at most three edges, conditioning on $M$ turns disconnected terms into connected ones, and this extension then covers models that lie outside $\cD$ before conditioning (Corollary~\ref{cor:reduced}).
\end{enumerate}
Statement~(ii) improves the local rate of \cite{FLSW} also for ferromagnetic models, inside $\cD$ and, up to logarithmic factors, in the whole subcritical region (Theorem~\ref{th:vanishing}).

Parts~(a) and~(b) of Theorem~\ref{th:edges} are contained in \cite[Lemma~A.5 and Theorem~2.2]{LLL}, and for subcritical ferromagnetic models part~(a) is \cite[Proposition~1.1]{FLSW}. We prove them in full for three reasons. First, the conditional theorem rests on them: together with the smoothness of the law of $M$ (Section~\ref{sec:smooth}) they give part~(c) and the lower bound $\Prb(M=m)\ge c/n$, which carries every moment estimate over to the graphs with exactly $m$ edges. Second, they cost little here: almost all of Sections~\ref{sec:glauber} and~\ref{sec:patterns} is needed for the conditional theorem in any case, and from there part~(a) takes a few lines (Lemma~\ref{lem:mean}) and part~(b) half a page (Section~\ref{sec:proofedges}). Third, the argument for~(b) is different. In \cite{LLL} the remainder in the normal approximation is controlled by a second Stein equation. Here we correct $M$ by small multiples of the two-star and triangle counts of the centred edge variables. The drift of the corrected count under the Glauber dynamics is linear in $M$ up to a bounded error (Lemma~\ref{lem:drifts}), so a single Stein equation suffices. The same drift identities give the constants of Proposition~\ref{prop:constants} and the moments of the exchangeable pair in Section~\ref{sec:swap}, and the same proofs, with logarithmic factors, give the edge-count part of Theorem~\ref{th:vanishing}.

\paragraph{Method.} We work directly on the set of graphs with $m$ edges, with an exchangeable pair that deletes an edge and inserts another one by two heat-bath decisions (Section~\ref{sec:swap}). Its first two conditional moments are expressed through the generator of the Glauber dynamics of the unconditioned model. We bound them under the unconditioned law, using Wu's Poincar\'e inequality under Dobrushin's condition \cite{Wu06} and no positivity, and we transfer the bounds to the slice $\{M=m\}$ with the lower bound $\Prb(M=m)\ge c/n$ that the local limit theorem provides. The key moment estimate states that a product of centred edge indicators spanning at least four vertices has expectation $O(n^{-2})$ (Lemma~\ref{lem:four}). We prove it with a second regression, for the centred number of common neighbours of the endpoints of an edge. The local limit theorem follows from general inequalities of R\"ollin and Ross \cite{RR15}, in which the reversibility of the Glauber dynamics gives smoothness of the law of $M$ (Section~\ref{sec:edges}).

\paragraph{Scope.} We treat the two-star statistic only. We do not address the conjecture of \cite{FLSW} for general subgraph counts. Outside the Dobrushin region we treat only the cases covered by Corollary~\ref{cor:reduction}, Theorem~\ref{th:vanishing} and Corollary~\ref{cor:reduced}. This work grew out of the study of $k$-order random graphs \cite{R26}, in which conditioning on the number of edges is natural and the induced coefficients have mixed signs. A $k$-order random graph of \cite{R26} whose law is invariant under vertex permutations is a model of the form~\eqref{eq:model}, with one graph $H_i$ for each graph with at most $k$ edges and no isolated vertices (so the order $k$ bounds the number of edges of the $H_i$, not their number). Its coefficient $\mu_O$ of the number $N_O$ of copies of a graph $O$ is $\mu_O=-|\mathrm{Aut}\,O|\,n^{2-v(O)}\beta_O$, so the scaling of the results below corresponds to bounded $n^{v(O)-2}\mu_O$. More generally, the name ERGM is used for any law $\mu(y)\propto\exp(\theta\cdot s(y))$ with a vector $s(y)$ of statistics, such as degree-based or geometrically weighted terms, vertex covariates, or sparse scalings. This work deals exclusively with the dense subgraph-count models~\eqref{eq:model}, in which a model is fixed by the graphs $H_2,\dots,H_k$ and the coefficients $\beta_1,\dots,\beta_k$.

\paragraph{Organization.} Section~\ref{sec:setting} states the results and, after each, describes what it means for the shape of the graph. Section~\ref{sec:glauber} gives the Poincar\'e inequality, covariance bounds and the mean edge density. Section~\ref{sec:patterns} proves the moment estimates and the drift identities. Section~\ref{sec:edges} proves Theorem~\ref{th:edges} and Proposition~\ref{prop:constants}. Section~\ref{sec:swap} proves Theorem~\ref{th:cclt} and its corollaries. Section~\ref{sec:vanishing} proves Theorem~\ref{th:vanishing}. Appendix~\ref{app:numerics} reports exact enumeration and simulations.

\section{Setting and results}\label{sec:setting}

\subsection{Notation}
Write $E_n=\binom{[n]}2$ for the set of $N=\binom n2$ unordered pairs of vertices. A graph is a vector $y\in\{0,1\}^{E_n}$, identified with its edge set $\{e\in E_n:y_e=1\}$. We write $Y$ for a random graph with law~\eqref{eq:model}, so $Y_e$ is the indicator that $e$ is an edge of $Y$. For pairs $e\ne f$ in $E_n$ write $e\sim f$ if they share exactly one vertex and $e\perp f$ if they are disjoint. The edge count and the two-star count are
\[
 M(y)=\sum_{e}y_e,\qquad W(y)=\sum_{\{e,f\}:\,e\sim f}y_ey_f ,
\]
the second sum running over unordered pairs. Recall from the introduction that $\inj(H,y)$ is the number of injective maps $\iota\colon V(H)\to[n]$ with $y_{\iota(u)\iota(v)}=1$ for every edge $uv$ of $H$, and $t(H,y)=\inj(H,y)/n^{v(H)}$. The exponent in~\eqref{eq:model} is the energy
\[
 \cH(y)=\sum_{i=1}^k\beta_i\,n^{2-v_i}\inj(H_i,y),\qquad e_i=e(H_i),\quad v_i=v(H_i).
\]
For each $i$ let $w_i$ be the number of unordered pairs of edges of $H_i$ that share a vertex, $b_i$ the number of pairs of disjoint edges, and $t_i$ the number of triangles; thus $w_i+b_i=\binom{e_i}2$, since two distinct edges share at most one vertex. For example, $(w_i,b_i,t_i)$ is $(1,0,0)$ for $K_{1,2}$, $(3,0,1)$ for $K_3$, $(3,0,0)$ for $K_{1,3}$, $(2,1,0)$ for the path $P_4$ and $(0,1,0)$ for $2K_2$. The count $w_i$ enters $\Psi$ below, $b_i$ enters the function $\Psi_\perp$ below and the influence bound of Lemma~\ref{lem:influence}, and $t_i$ enters only Proposition~\ref{prop:constants} and the field expansion of Lemma~\ref{lem:field}. We write $\ff xr=x(x-1)\cdots(x-r+1)$ for falling factorials, following Graham, Knuth and Patashnik \cite{GKP}. Let $\sigma(t)=1/(1+e^{-t})$ and $\logit p=\log(p/(1-p))$.

The mean-field approximation, explained below, uses three functions of an edge density $x\in[0,1]$: the mean field $\Phi$ and the two-star interaction $\Psi$, which are polynomials, and the mean-field map $\varphi$, a logistic function of $\Phi$,
\[
\Phi(x)=\sum_{i=1}^k\beta_ie_ix^{e_i-1},\qquad \varphi(x)=\sigma\big(2\Phi(x)\big),\qquad \Psi(x)=\sum_{i=2}^k\beta_iw_ix^{e_i-2}.
\]
They are obtained by evaluating the exponent of~\eqref{eq:model}, and its changes when one or two pairs are added, in expectation over the Erd\H{o}s--R\'enyi graph $Y^x\sim G(n,x)$ with edge probability $x$, in which each pair is an edge with probability $x$, independently of the others. Let $T(x)=\sum_{i=1}^k\beta_ix^{e_i}$, so that the exponent of~\eqref{eq:model} has mean $n^2T(x)+O(n)$ at $Y^x$. Then $\Phi=T'$, and $2\Phi(x)$ is, up to $O(1/n)$, the mean at $Y^x$ of the change in the exponent when one pair is added (the local field of Section~\ref{sec:glauber}); this is why $\Phi$ is called the mean field. To see what $\varphi$ means, fix a pair $e$ of vertices. Under~\eqref{eq:model}, the conditional probability that $e$ is an edge, given which of the other pairs are edges, is exactly $\sigma(J_e)$, where $J_e$ is the change in the exponent when $e$ is added to the graph. If the other pairs form a graph $G(n,x)$, then $J_e$ is close to its mean $2\Phi(x)$, so $e$ is an edge with probability close to $\varphi(x)=\sigma(2\Phi(x))$. For example, in the two-star model the exponent is $2\beta_1M+2\beta_2W/n$, and adding $e=\{u,v\}$ raises $W$ by $d_u+d_v$, where the degrees $d_u,d_v$ are counted without $e$, so $J_e=2\beta_1+2\beta_2(d_u+d_v)/n$; this is close to $2\beta_1+4\beta_2x=2\Phi(x)$ when the degrees $d_u,d_v$ are close to $nx$. The picture is consistent only if this probability equals the density $x$ assumed for the other pairs, that is, if $x=\varphi(x)$. This is why the fixed point $\rho=\varphi(\rho)$ is the edge density of the model, the parameter $p$ of the Erd\H{o}s--R\'enyi graph that the model resembles. Equivalently, the fixed points of $\varphi$ are the critical points of $T(x)-\frac12\{x\log x+(1-x)\log(1-x)\}$, the variational problem of Chatterjee and Diaconis \cite{CD13} restricted to constant graphons. Next, $\frac12T''(x)=\sum_i\beta_i\binom{e_i}2x^{e_i-2}$ splits as $\Psi(x)+\Psi_\perp(x)$, with $\Psi_\perp(x)=\sum_{i\ge2}\beta_ib_ix^{e_i-2}$. At $Y^x$, adding two pairs that share a vertex changes the exponent by $2\Psi(x)/n+O(n^{-2})$ more than the sum of the two single changes, on average, and two disjoint pairs by $8\Psi_\perp(x)/n^2+O(n^{-3})$. Thus $\Psi$ is the effective two-star coefficient, equal to $\beta_2$ for the two-star model; it alone enters the degrees and the two-star results, while the edge count depends on $\varphi'(\rho)=2q_\rho\Phi'(\rho)=4q_\rho\{\Psi(\rho)+\Psi_\perp(\rho)\}$, with $q_\rho=\rho(1-\rho)$. These functions are not moments of the random graph, but they determine its first moments and its variances: $\rho$ is the limiting edge density, $\varphi'(\rho)$ fixes the variance of the edge count (Theorem~\ref{th:edges}), and $\Psi$ fixes the variance of the degrees (Corollary~\ref{cor:degree}). The functions $T$, $\Phi$ and $\Psi$ are polynomials, that is, ordinary (not exponential) generating functions in the edge density $x$: with the coefficient extractor $[x^r]$ of Graham, Knuth and Patashnik \cite{GKP}, $[x^r]\,T(x)$ is the sum of the coefficients $\beta_i$ of the graphs $H_i$ with $r$ edges, and $T^{(j)}(x)=\sum_i\beta_i\ff{e_i}jx^{e_i-j}$.

Terms with $w_i=0$ are absent from $\Psi$; in the same way, a term whose numerical coefficient is zero, such as $w_i$, $b_i$, $t_i$, $e_i-1$ or $\ff{e_i}j$, is omitted from every sum, whatever power or falling factorial multiplies it. Since $\sigma'\le1/4$ and $|2\Phi'(x)|\le2\sum_{i\ge2}|\beta_i|e_i(e_i-1)=4\alpha$, we have $|\varphi'|\le\alpha$ on $[0,1]$. On $\cD$ the map $\varphi$ is therefore a contraction of $[0,1]$: it maps $[0,1]$ into itself, and $|\varphi(x)-\varphi(x')|\le\alpha|x-x'|$ for all $x,x'\in[0,1]$ by the mean value theorem, with $\alpha<1$. By the contraction mapping principle (Banach's fixed point theorem), $\varphi$ has a unique fixed point
\[
\rho=\varphi(\rho)\in(0,1),
\]
which lies in $(0,1)$ because $\sigma$ takes values in $(0,1)$, and the iterates $\varphi(x),\varphi(\varphi(x)),\dots$ converge to $\rho$ from every starting point $x$.
The number $\rho$ plays the role of the edge probability $p$ of the Erd\H{o}s--R\'enyi graph that the model resembles. For $p\in(0,1)$ put
\[
 q=p(1-p),\qquad a_*=2q\Psi(p),\qquad \tau=\frac{1}{1-a_*},
\]
where we write $\tau(p)$ when the argument matters, and at $p=\rho$ put $q_\rho=\rho(1-\rho)$, $d=1-\varphi'(\rho)$ and $v=Nq_\rho/d$. Since $q\le1/4$ and $w_i\le\binom{e_i}{2}$, we have $2|a_*|\le\alpha$, so $\tau$ lies between $(1+\alpha/2)^{-1}$ and $(1-\alpha/2)^{-1}$, and $d\ge1-\alpha$.

We write $d_K$ for the Kolmogorov distance (the supremum distance between distribution functions) and $d_W$ for the Wasserstein distance (the supremum of $|\E h(X)-\E h(Y)|$ over one-Lipschitz functions $h$). $Z$ denotes a standard normal variable.

\paragraph{Uniformity.} We fix $k$, the graphs $H_2,\dots,H_k$ and a compact set $\cK$ of vectors $(\beta_1,\dots,\beta_k)$ with $\alpha(\beta)<1$. The vector $\beta$ may depend on $n$ as long as it stays in $\cK$. All constants $C,c$ below depend only on $\cK$, the graphs, and the further parameters named in each statement ($K$, $s$, $\eps$); they do not depend on $n$, $m$ or $\beta\in\cK$. In statements about a fixed pattern, polynomial or finite set of pairs they also depend on its size. Unless a finite range of $n$ is given, the statements hold for $n\ge n_0$, where $n_0$ depends on the same data as the constants, and $m$ always denotes an integer. A limit in law is called uniform for $\beta\in\cK$ if it holds along every sequence $\beta=\beta^{(n)}$ in $\cK$.

\paragraph{The graph at first order.} Whatever the signs of the coefficients, a graph $Y$ with law~\eqref{eq:model} and $\beta\in\cK$ looks at first order like the Erd\H{o}s--R\'enyi graph $G(n,\rho)$. Given all other pairs, each pair is an edge with probability between $c_0$ and $1-c_0$ for a constant $c_0>0$ (Section~\ref{sec:glauber}). Revealing the pairs one at a time therefore gives a coupling with $G(n,c_0)\subseteq Y\subseteq G(n,1-c_0)$, so with probability tending to one $Y$ is connected and has diameter two. By Lemmas~\ref{lem:mean} and~\ref{lem:lp}, $\norm{t(H,Y)-\rho^{e(H)}}_s=O(1/n)$ for each fixed graph $H$ and each $s\ge1$, and for every $\eps>0$ all degrees lie within $n^{1/2+\eps}$ of $(n-1)\rho$ with probability tending to one. In particular $Y$ is quasirandom, in the density-$\rho$ form of the property of vertex subsets of Chung, Graham and Wilson \cite{CGW89}: with probability tending to one, every set of at least $\eps n$ vertices spans edge density $\rho+o(1)$. The graph thus has no hubs and no denser or sparser regions of linear size. At a given $\rho$, the coefficients and their signs show up only in the fluctuations, which the results below describe.

\subsection{Results}

\begin{theorem}[Edge count]\label{th:edges}
Let $\widetilde p=\E M/N$ and $\bar m=\E M=N\widetilde p$. Then
\begin{enumerate}[label=(\alph*)]
\item $|\widetilde p-\rho|\le C/n$;
\item $|\Var M/v-1|+d_K\big((M-\bar m)/\sqrt v,Z\big)+d_W\big((M-\bar m)/\sqrt v,Z\big)\le C/n$;
\item if $G$ is the integer nearest to $\bar m+\sqrt vZ$, then $\sup_{m\in\mathbb Z}|\Prb(M=m)-\Prb(G=m)|\le Cn^{-3/2}$.
\end{enumerate}
In particular, for every $K$ there are $c_K>0$ and $n_K$ such that $\Prb(M=m)\ge c_K/n$ whenever $|m-N\rho|\le Kn$ and $n\ge n_K$.
\end{theorem}

Theorem~\ref{th:edges} is proved in Section~\ref{sec:proofedges}; part~(a) is Lemma~\ref{lem:mean}.

\emph{In the graph.} The graph has edge density $\rho$, as $G(n,\rho)$ does, and its number of edges fluctuates on the same scale $\sqrt N$, with variance multiplied by $1/d$. When $\varphi'(\rho)>0$, as for attractive terms, the edge count varies more than in $G(n,\rho)$; when $\varphi'(\rho)<0$ it varies less. Part~(c) says that the law of $M$ is a smooth discretized Gaussian down to single values, so the model is a smooth mixture of its fixed-edge slices $\{M=m\}$, which Theorem~\ref{th:cclt} describes.

\begin{theorem}[Two-stars given the edge count]\label{th:cclt}
Fix $K>0$ and $\eps>0$. For an integer $m$ with $|m-N\rho|\le Kn$ let $p=m/N$, let $q$ and $\tau$ be evaluated at $p$, and put
\[
 m_n=N(n-2)p^2+2Nq^2\Psi(p)\tau,\qquad s_n^2=Nnq^2\tau^2 .
\]
Then, uniformly in such $m$,
\[
 d_W\Big(\law\big((W-m_n)/s_n\,\big|\,M=m\big),\,Z\Big)\le C_{K,\eps}\,n^{-1/2+\eps}.
\]
\end{theorem}

Theorem~\ref{th:cclt} is proved in Section~\ref{sec:proofcclt}.

\emph{In the graph.} Since the degrees add up to $2m$, the two-star count $W=\sum_j\binom{d_j}2$ given $M=m$ measures only how unevenly the edges are spread over the vertices. A positive $\Psi$ spreads the degrees more widely around $2m/n$, and a negative $\Psi$ makes the graph closer to regular, always on the scale $\sqrt n$. Triangles and longer paths affect this spread only through their contributions to $\Psi$.

\begin{remark}\label{rem:cclt}
(1) The centre and the scale depend on the higher coefficients only through $\Psi(p)$. Graphs without two-stars, such as two disjoint edges, do not enter them, although they enter $\rho$ and $d$.

(2) When $\beta_i\ge0$ for all $i\ge2$ and the model is subcritical, \cite[Theorem~1.1]{FLSW} gives the same centre and scale: if $S_0$ denotes the sum $\sum_{i\ge2}\beta_iw_ip^{e_i-1}$ that appears there, then $S_0=p\Psi(p)$ and $1-2(1-p)S_0=1/\tau$. There $p$ is the exact mean edge density of the model for a suitable $\beta_1$, with the parameters in a compact subcritical set; the law given $M=m$ does not depend on this choice.

(3) The loss $n^{\eps}$ comes only from transferring moment bounds from the unconditioned law to the slice $\{M=m\}$. The three error terms of the Stein argument are of orders $n^{-1/2}$, $n^{-1/2}$ and $n^{-1}$ (Section~\ref{sec:swap}).

(4) The variance converges as well: $\Var(W\mid M=m)=s_n^2\,\big(1+O_{K,\eps}(n^{-1/2+\eps})\big)$, uniformly in the same $m$. This is proved at the end of Section~\ref{sec:proofcclt}; it does not follow from Wasserstein convergence alone.
\end{remark}

\begin{proposition}[Signed constants]\label{prop:constants}
Let $p=\rho$ in the definitions of $q,a_*,\tau$. Let $c_1=\Cov(Y_e,Y_f)$ for $e\sim f$ and $c_2=\Cov(Y_e,Y_f)$ for $e\perp f$. Then
\begin{equation}\label{eq:covlim}
 nc_1=q(\tau-1)+O(n^{-1}),\qquad n^2c_2=2q\Big\{\frac1d-1-2(\tau-1)\Big\}+O(n^{-1}).
\end{equation}
Moreover, with $\gamma=6q\sum_{i}\beta_it_i\rho^{e_i-3}$ and
\[
 L_0=2\sum_{i=1}^k\beta_i\Big[(e_i-2)w_iq(\tau-1)\rho^{e_i-3}+(e_i-3)t_i\gamma q^2\rho^{e_i-4}-e_i\Big(\binom{v_i}2-1\Big)\rho^{e_i-1}\Big],
\]
where terms with $w_i=0$ or $t_i=0$ are omitted,
\begin{equation}\label{eq:meanlim}
 n(\widetilde p-\rho)=\frac{qL_0+(1-2\rho)(2a_*^2\tau+\gamma^2q)/2}{d}+O(n^{-1/2}).
\end{equation}
\end{proposition}

Proposition~\ref{prop:constants} is proved in Section~\ref{sec:proofconstants}.

For subcritical models with $\beta_i>0$ for all $i\ge2$, Fang, Liu, Su and Wang \cite[Remark~1.5 and Lemma~B.1]{FLSW} gave a formula for the limit of $n(\widetilde p-\rho)$, with the same error $O(n^{-1/2})$. Winstein \cite[Theorem~1.2 and Section~3.2]{Win26} extended the bound $\widetilde p-\rho=O(1/n)$ to the phases of ferromagnetic models outside the subcritical region, and discussed whether this order is sharp. Proposition~\ref{prop:constants} gives the limit for coefficients of either sign. The constant printed in \cite{FLSW} differs from~\eqref{eq:meanlim}: for the two-star model at $\rho=1/2$ it equals $0$, while~\eqref{eq:meanlim} gives $-\beta_2/(1-\beta_2)$, which agrees with simulations, as in the following example.

For example, for the two-star model ($k=2$, $H_2=K_{1,2}$) with $\beta_2=-0.8$ at $\rho=1/2$, formula~\eqref{eq:meanlim} gives $n(\widetilde p-\rho)\to4/9$; simulations at $n=200$ give $0.443\pm0.009$ (Appendix~\ref{app:numerics}). Proposition~\ref{prop:constants} is an asymptotic equality, with signs: when $\Psi(\rho)<0$ is fixed and $n$ is large, adjacent edges are negatively correlated. The covariance bounds of Section~\ref{sec:glauber} give only the orders $1/n$ and $1/n^2$.

\emph{In the graph.} For a fixed model and large $n$, two edges at a common vertex attract each other when $\Psi(\rho)>0$ and repel each other when $\Psi(\rho)<0$; this is the edge-level source of the degree spread in Theorem~\ref{th:cclt}. The covariance of two disjoint edges is what remains of the edge-count variance $Nq/d$ after the contributions of single edges and of pairs sharing a vertex. The mean degree differs from $(n-1)\rho$ by about $n(\widetilde p-\rho)$, a constant given by~\eqref{eq:meanlim}; in the example above each vertex has on average $4/9$ more neighbours.

\begin{corollary}[Degree variance]\label{cor:degree}
Let $d_j$ be the degree of vertex $j$ and $s^2=n^{-1}\sum_j(d_j-2M/n)^2$. On $\{M=m\}$, with $p,q,\tau,m_n,s_n$ as in Theorem~\ref{th:cclt},
\[
 \frac{s^2}{(n-1)q}=\tau+\tau\sqrt{\frac{2}{n-1}}\;\frac{W-m_n}{s_n}.
\]
Hence, given $M=m$, $\sqrt{n-1}\,(s^2/((n-1)q)-\tau)$ is within $C_{K,\eps}n^{-1/2+\eps}$ of $N(0,2\tau^2)$ in Wasserstein distance. Unconditionally, let $\hat p=M/N$ and $\hat q=\hat p(1-\hat p)$, and let
\[
 \widehat\Psi=\frac{1}{2\hat q}\Big(1-\frac{(n-1)\hat q}{s^2}\Big)
\]
be the corresponding estimator of $\Psi(\rho)$. Then, uniformly for $\beta\in\cK$,
\[
 \frac{\sqrt n}{\sqrt2\,\tau(\rho)}\Big(\frac{s^2}{(n-1)\hat q}-\tau(\rho)\Big)\to N(0,1)
 \qquad\text{and}\qquad
 \sqrt{2n}\,q_\rho\,\tau(\rho)\,\big(\widehat\Psi-\Psi(\rho)\big)\to N(0,1)
\]
in law.
\end{corollary}

Corollary~\ref{cor:degree} is proved in Section~\ref{sec:proofcor}. For a fixed $\beta$ the two limits say that, in law,
\[
 \sqrt n\,\Big(\frac{s^2}{(n-1)\hat q}-\tau(\rho)\Big)\to N\big(0,2\tau(\rho)^2\big)
 \qquad\text{and}\qquad
 \sqrt n\,\big(\widehat\Psi-\Psi(\rho)\big)\to N\Big(0,\frac{1}{2q_\rho^2\tau(\rho)^2}\Big).
\]
When $\beta$ varies with $n$ the variances on the right may vary too, which is why the corollary is stated in normalized form. Where $\hat q=0$ or $s^2=0$ the two statistics are defined arbitrarily.

For $k=2$ and $H_2=K_{1,2}$ we have $\Psi=\beta_2$, so $\widehat\Psi$ estimates the two-star coefficient at rate $n^{-1/2}$. Statistics of this kind for the two-star model were studied by Mukherjee and Xu \cite{MX}.

\emph{In the graph.} To leading order, the degree variance of the graph is $\tau$ times that of a uniform random graph with the same number of edges, and so is its standard deviation over samples with that number of edges (Remark~\ref{rem:cclt}(4)). The spread of the degrees is therefore the feature of the shape that carries the interactions at this order: a single graph determines $\Psi$ with an error of order $n^{-1/2}$ in probability, while graphs without two-stars, such as two disjoint edges, do not enter $\tau$. Figure~\ref{fig:degrees} shows this for the two-star model.

\begin{figure}[ht]
\centering
\includegraphics{two-star-figure.pdf}
\caption{Repulsion evens out the degrees and attraction spreads them, at the same number of edges. The two-star model is simulated with $n=200$ given $M=\frac12N$, for $\beta_2=-0.8$, $0$ and $0.8$; for $\beta_2=0$ the graph is uniform. (a)~The degrees of one simulated graph for each $\beta_2$, in decreasing order; its degree variance is typical for that $\beta_2$. (b)~Histograms of the scaled degree variance $s^2/((n-1)q)$ over $20\,000$ simulated graphs for each $\beta_2$. The curves are not fitted: they are the normal densities with mean $\tau$ and variance $2\tau^2/(n-1)$ given by Corollary~\ref{cor:degree}, with $\tau=\frac57$, $1$ and $\frac53$. The graphs were sampled by a Metropolis chain that exchanges an edge with a pair that is not an edge.}
\label{fig:degrees}
\end{figure}

The Erd\H{o}s--R\'enyi hypothesis $\beta_2=\dots=\beta_k=0$ makes the law given $M=m$ uniform on the graphs with $m$ edges. Under this uniform law write $\E_0$ and $\Var_0$; with $L=N(n-2)$, $\delta=2(n-2)$ and $p_j=\ff mj/\ff Nj$ we have $\E_0W=Lp_2$ and
\begin{equation}\label{eq:nullvar}
 \Var_0W=L(p_2-p_4)+N\delta(\delta-1)(p_3-p_4)+L^2(p_4-p_2^2),
\end{equation}
as shown in the proof of Corollary~\ref{cor:test}.

\begin{corollary}[Conditional two-star test]\label{cor:test}
Let $Z_W=(W-\E_0W)/(\Var_0W)^{1/2}$. Under a model as in Theorem~\ref{th:cclt}, given $M=m$,
\[
 Z_W=\tau\,\frac{W-m_n}{s_n}+\Delta_n+R,\qquad \Delta_n=(\tau-1)\sqrt{\frac{n-1}{2}},
\]
where $\E(|R|\mid M=m)\le C_Kn^{-1/2}$. Consequently $\Prb(Z_W>z\mid M=m)=\Prb(\tau Z+\Delta_n>z)+o(1)$ uniformly in $z\in\mathbb R$ and in $m$ with $|m-N\rho|\le Kn$.
\end{corollary}

Corollary~\ref{cor:test} is proved in Section~\ref{sec:proofcor}.

If $\Psi$ is of order $n^{-1/2}$, for instance $\Psi(\rho)=\theta/\sqrt n$ along a sequence of models in $\cK$, then $\tau\to1$ and $\Delta_n=\sqrt2\,q_\rho\theta+o(1)$, so the test has nontrivial power on this scale, with a limit whenever $q_\rho$ converges. The proof needs the null standard deviation with relative error $o(n^{-1/2})$, because $\Delta_n$ grows like $\sqrt n$ for fixed alternatives; formula~\eqref{eq:nullvar} gives relative error $O(1/n)$.

\emph{In the graph.} The test asks whether the degrees of the observed graph are more or less spread out than those of a uniform graph with the same number of edges. A fixed $\Psi\ne0$ changes the degree variance by a constant factor, and the two-sided test detects it with probability tending to one. A $\Psi$ of order $n^{-1/2}$ changes it by a relative amount of order $n^{-1/2}$, which is just detectable.

\paragraph{Models with at most three edges.} Up to isomorphism there are eight graphs without isolated vertices and with at most three edges: one with one edge, two with two edges and five with three edges. With $w$, $b$ and $t$ the numbers of pairs of edges that share a vertex, of pairs of disjoint edges and of triangles, as in Section~\ref{sec:setting}, they are the following.
\begin{center}
	\begin{tabular}{lcccccccc}
		\toprule
		$H$ & $K_2$ & $K_{1,2}$ & $2K_2$ & $K_3$ & $K_{1,3}$ & $P_4$ & $K_{1,2}\sqcup K_2$ & $3K_2$\\
		\midrule
		$e(H)$ & $1$ & $2$ & $2$ & $3$ & $3$ & $3$ & $3$ & $3$\\
		$v(H)$ & $2$ & $3$ & $4$ & $3$ & $4$ & $4$ & $5$ & $6$\\
		$(w,b,t)$ & $(0,0,0)$ & $(1,0,0)$ & $(0,1,0)$ & $(3,0,1)$ & $(3,0,0)$ & $(2,1,0)$ & $(1,2,0)$ & $(0,3,0)$\\
		$|\mathrm{Aut}\,H|$ & $2$ & $2$ & $8$ & $6$ & $6$ & $2$ & $4$ & $48$\\
		\bottomrule
	\end{tabular}
\end{center}
A model with $e_i\le3$ for all $i$ is therefore given by at most eight coefficients, one for each of these graphs. Three of the graphs are disconnected: $2K_2$, $K_{1,2}\sqcup K_2$ and $3K_2$.
Given $M$, disconnected counts with at most three edges are affine in connected ones. Writing $N_H$ for the number of copies of $H$ in $y$ (so that $\inj(H,y)=|\mathrm{Aut}\,H|\,N_H$), one has
\begin{equation}\label{eq:affine}
\begin{aligned}
 N_{2K_2}&=\tbinom M2-W,\qquad N_{K_{1,2}\sqcup K_2}=(M-2)W-3N_{K_3}-3N_{K_{1,3}}-2N_{P_4},\\
 N_{3K_2}&=\tbinom M3-(M-2)W+2N_{K_3}+2N_{K_{1,3}}+N_{P_4},
\end{aligned}
\end{equation}
the first and the third by classifying pairs and triples of edges, the second by counting a marked two-star together with a third edge. Substituting~\eqref{eq:affine} into the energy, with $\inj(H,y)=|\mathrm{Aut}\,H|\,N_H$, shows that, given $M=m$, a model with all $e_i\le3$ has the law of the model with only the connected graphs $K_{1,2},K_3,K_{1,3},P_4$ and the reduced coefficients
\begin{equation}\label{eq:reduced}
\begin{aligned}
 \beta'_{K_{1,2}}&=\beta_{K_{1,2}}-\frac{4\beta_{2K_2}}{n}+\frac{2(m-2)}{n^2}\Big(\beta_{K_{1,2}\sqcup K_2}-\frac{12\beta_{3K_2}}{n}\Big),\qquad
 \beta'_{K_3}=\beta_{K_3}-\frac{2\beta_{K_{1,2}\sqcup K_2}}{n^2}+\frac{16\beta_{3K_2}}{n^3},\\
 \beta'_{K_{1,3}}&=\beta_{K_{1,3}}-\frac{2\beta_{K_{1,2}\sqcup K_2}}{n}+\frac{16\beta_{3K_2}}{n^2},\qquad
 \beta'_{P_4}=\beta_{P_4}-\frac{4\beta_{K_{1,2}\sqcup K_2}}{n}+\frac{24\beta_{3K_2}}{n^2},
\end{aligned}
\end{equation}
and any edge coefficient, which does not change the law on the slice. On the window $|m-N\rho|\le Kn$ the first coefficient is $\beta_{K_{1,2}}+\rho\beta_{K_{1,2}\sqcup K_2}+O(1/n)$, and the others converge to $\beta_{K_3},\beta_{K_{1,3}},\beta_{P_4}$.

\begin{corollary}[Reduction]\label{cor:reduction}
Let $\rho\in(0,1)$ and the coefficients $\beta_i$ be fixed, let $e_i\le3$ for all $i$, and suppose that the limiting reduced vector $(\beta_{K_{1,2}}+\rho\beta_{K_{1,2}\sqcup K_2},\beta_{K_3},\beta_{K_{1,3}},\beta_{P_4})$ satisfies~\eqref{eq:dobrushin}. Then the conclusion of Theorem~\ref{th:cclt} holds for the original model, uniformly for $|m-N\rho|\le Kn$, with $\Psi$ computed from the original coefficients.
\end{corollary}

Corollary~\ref{cor:reduction} is proved in Section~\ref{sec:proofcor}.

For example, $\beta_{K_{1,2}}=0.5$ and $\beta_{2K_2}=-1$ give $\alpha=1.5$, but the reduced vector has $\beta'_{K_{1,2}}=0.5+4/n$ and $\alpha=0.5+4/n$. For graphs with more than three edges a disconnected count can contain a product of two connected counts, and there is no affine reduction of this kind in general; Theorem~\ref{th:cclt} handles disconnected graphs directly.

\emph{In the graph.} By~\eqref{eq:affine}, $N_{2K_2}=\binom M2-W$, so a term in pairs of disjoint edges acts mainly on the number of edges: it reweights the law of $M$, and on a slice $\{M=m\}$ it is a two-star term of size $O(1/n)$. A two-star together with a separate edge acts on a slice as a two-star with $\rho$ times its coefficient, plus small terms in triangles, three-stars and paths. For patterns with at most three edges, the shape of the graph at a given number of edges is thus governed by connected patterns only.

\paragraph{Vanishing perturbations of a ferromagnetic model.} Let $\beta=\beta^{(n)}\to\beta^0$, where $\beta^0_i\ge0$ for $i\ge2$ and the mean-field map $\varphi_0$ of $\beta^0$ has exactly one fixed point $\rho_0$, and $\varphi_0'(\rho_0)<1$. The coefficients $\beta^{(n)}_i$ may have either sign. For large $n$ the map $\varphi$ of $\beta^{(n)}$ has a unique fixed point $\rho_n\to\rho_0$ (Section~\ref{sec:vanishing}).

\begin{theorem}\label{th:vanishing}
Under these assumptions, Theorem~\ref{th:cclt} holds with $\rho_n$ in place of $\rho$, and Theorem~\ref{th:edges} holds with $\rho_n$ in place of $\rho$ and with the bounds in (b) and (c) multiplied by a fixed power of $\log n$.
\end{theorem}

Theorem~\ref{th:vanishing} is proved in Section~\ref{sec:vanishing}.

Here the limiting model may lie outside $\cD$: a subcritical ferromagnetic model can have $\alpha\ge1$. The coefficients at finite $n$ may be repulsive, and the model is then outside the scope of \cite{FLSW}. This happens in the reduction~\eqref{eq:reduced}: if $\beta_{K_{1,2}\sqcup K_2}>0$ and $\beta_{K_3}=\beta_{K_{1,3}}=\beta_{P_4}=0$, the reduced coefficients of $K_3$, $K_{1,3}$ and $P_4$ are negative for all large $n$, although they tend to zero.

\begin{corollary}\label{cor:reduced}
Let $\rho\in(0,1)$ and the coefficients $\beta_i$ be fixed, and let $e_i\le3$ for all $i$. Suppose that the limiting reduced vector of Corollary~\ref{cor:reduction} has nonnegative coefficients and that, with the edge coefficient chosen to make $\rho$ a fixed point, the limiting reduced model is subcritical with unique fixed point $\rho$. Then the conclusion of Theorem~\ref{th:cclt} holds, uniformly for $|m-N\rho|\le Kn$.
\end{corollary}

Corollary~\ref{cor:reduced} is proved at the end of Section~\ref{sec:vanishing}.

\emph{In the graph.} A repulsive perturbation that vanishes as $n$ grows leaves the picture of the ferromagnetic limit model in place: the constants $\tau$ and $d$ are computed from the perturbed coefficients and converge to those of the limit model, and the edge count and the two-star count given $M$, each normalized by its own centre and scale, have the same normal limits. This covers models whose coefficients are attractive but whose reduced coefficients on a slice, as in~\eqref{eq:reduced}, are slightly repulsive.

\section{Glauber dynamics, a Poincar\'e inequality and covariances}\label{sec:glauber}

This section introduces the main tool of the proofs: a Markov chain on graphs whose stationary law is $\mu$, and the Poincar\'e inequality that it yields. Throughout Sections~\ref{sec:glauber}--\ref{sec:swap}, $\beta\in\cK$ and $Y$ denotes a random graph with law $\mu$. The letters $F$ and $G$ denote real functions of the graph, $F,G\colon\{0,1\}^{E_n}\to\mathbb R$, such as $M$ or $W$.

\paragraph{Discrete derivatives and the local field.} For a pair $e$ let $y^{e1}$ and $y^{e0}$ be the graph $y$ with $e$ made an edge and a non-edge, respectively. The discrete derivative
\[
d_eF(y)=F(y^{e1})-F(y^{e0})
\]
is the change of $F$ when $e$ is switched from non-edge to edge; it does not depend on $y_e$. Every function $F$ is a multilinear polynomial in the coordinates, $F(y)=\sum_{S\subseteq E_n}m_F(S)\prod_{e\in S}y_e$, where $m_F$ is the M\"obius inversion of $F$ viewed as a set function on $2^{E_n}$; evaluated on $[0,1]^{E_n}$, this polynomial is the multilinear extension of $F$ used in \cite{R26}. Since it is affine in each coordinate, $d_eF$ is its partial derivative $\partial F/\partial y_e$, and $P_eF$ below is the extension evaluated with $y_e$ replaced by $\pi_e$. The local field $J_e=d_e\cH$ is the change in the exponent of~\eqref{eq:model}. Since $\mu(y^{e1})/\mu(y^{e0})=e^{J_e}$, the conditional probability that $e$ is an edge, given all other pairs, is
\[
\pi_e=\mu\big(Y_e=1\,\big|\,Y_f=y_f,\ f\ne e\big)=\frac{e^{J_e}}{1+e^{J_e}}=\sigma(J_e).
\]
A pair lies in the image of exactly $2e_i\ff{(n-2)}{v_i-2}$ injective maps of $H_i$ (choose the edge of $H_i$ sent to $e$, its orientation, and the images of the other $v_i-2$ vertices), and each such map changes $\cH$ by at most $|\beta_i|n^{2-v_i}$. Hence $|J_e|\le2\sum_i|\beta_i|e_i$, and $\pi_e\in[c_0,1-c_0]$ with $c_0=\sigma\big(-2\sum_i|\beta_i|e_i\big)>0$. We write $q_e=\pi_e(1-\pi_e)$ for the conditional variance of $Y_e$.

\paragraph{The dynamics.} The heat-bath Glauber dynamics, studied for these models in \cite{BBS11,GN,RR19}, is the Markov chain on graphs that, at each step, chooses a pair $e$ uniformly at random and redraws $Y_e$ from its conditional law: $e$ becomes an edge with probability $\pi_e$ and a non-edge otherwise. Since each step redraws one coordinate from its conditional law under $\mu$, the law $\mu$ is stationary and the chain is reversible. In operator form, let
\[
P_eF(y)=\pi_e(y)F(y^{e1})+\big(1-\pi_e(y)\big)F(y^{e0})=\E\big[F(Y)\,\big|\,Y_f=y_f,\ f\ne e\big]
\]
be the conditional expectation of $F$ given the other coordinates. Then $PF(y)=N^{-1}\sum_eP_eF(y)$ is the expected value of $F$ after one step from $y$, and $L=N(P-I)$ is the generator of the chain in continuous time, in which each pair is redrawn at rate one. Each $P_e$ is an orthogonal projection in $L^2(\mu)$, so $P$ is self-adjoint with spectrum in $[0,1]$.

\paragraph{The Dirichlet form.} Given the other coordinates, $F=F(y^{e0})+Y_e\,d_eF$ is affine in $Y_e$, so the conditional covariance of $F$ and $G$ is $q_e\,d_eF\,d_eG$. Since $-L=\sum_e(I-P_e)$ and $\E[(F-P_eF)\,G]$ is the expected conditional covariance,
\begin{equation}\label{eq:dirichlet}
	\E[(-LF)\,G]=\sum_e\E\big[q_e\,d_eF\,d_eG\big].
\end{equation}
The left side is the Dirichlet form of the chain. Combined with a bound on the spectral gap, it gives the Poincar\'e inequality of Proposition~\ref{prop:poincare}, which bounds the variance of any function by the sizes of its discrete derivatives; all moment bounds below rest on it.

\paragraph{How much one pair influences another.} The rest of this section answers three questions in turn: how much the state of one pair can change the edge probability of another, how fast the dynamics therefore forgets its starting graph, and what this implies for variances, covariances and the mean edge density. Everything starts from the first question. The conditional probability $\pi_e=\sigma(J_e)$ depends on the other pairs only through the local field $J_e$, so switching a pair $f$ moves $\pi_e$ by an amount controlled by the mixed difference $d_fd_e\cH$. This difference counts, with weights, the copies of the graphs $H_i$ that use both $e$ and $f$. Two pairs that share a vertex can lie together in many more copies than two disjoint pairs, so there are two orders of magnitude. In the two-star model, for example, $d_fd_e\cH=2\beta_2/n$ if $e\sim f$ and $0$ if $e\perp f$. The following lemma gives the bounds in general, and shows that the total influence of all the pairs on one of them is at most $\alpha$.

\begin{lemma}[Influences]\label{lem:influence}
	For $e\ne f$ let $C_{ef}=\sup_y|d_f\pi_e(y)|$, and let $C_{ee}=0$. Put $a=\frac12\sum_{i\ge2}|\beta_i|w_i$ and $b=2\sum_{i\ge2}|\beta_i|b_i$. Then $C_{ef}\le a/n$ if $e\sim f$ and $C_{ef}\le b/n^2$ if $e\perp f$. Let $A_1$ and $A_2$ be the adjacency matrices of the relations $\sim$ and $\perp$ on $E_n$, and $\bar C=(a/n)A_1+(b/n^2)A_2$. Every row and column of $\bar C$ sums to at most $2a+b/2=\alpha$.
\end{lemma}

\begin{proof}
	Since $\sigma'\le1/4$, we have $C_{ef}\le\frac14\sup|d_fd_e\cH|$, and it remains to count. The mixed difference $d_fd_e\cH$ is a sum of $\beta_in^{2-v_i}$ over the injective maps of $H_i$ whose image contains $e$ and $f$ and whose other image pairs are edges of $y$.
	
	Suppose first that $e\sim f$. Such a map sends an ordered pair of adjacent edges of $H_i$ onto $(e,f)$, and this fixes the images of their three vertices. There are $2w_i$ ordered pairs of adjacent edges, and $\ff{(n-3)}{v_i-3}\le n^{v_i-3}$ ways to place the other vertices, so $|d_fd_e\cH|\le2\sum_{i\ge2}|\beta_i|w_i/n=4a/n$. Suppose now that $e\perp f$. There are $8b_i$ ways to send a pair of disjoint edges onto $e$ and $f$ (choose which goes to $e$ and the two orientations), and only $\ff{(n-4)}{v_i-4}\le n^{v_i-4}$ ways to place the other vertices, because four images are now fixed instead of three. Hence $|d_fd_e\cH|\le8\sum_{i\ge2}|\beta_i|b_i/n^2=4b/n^2$. Dividing by four gives the two bounds on $C_{ef}$.
	
	The bound $b/n^2$ for a disjoint pair carries one more factor $1/n$ than the bound $a/n$ for an adjacent one, but there are more disjoint pairs, by a factor of order $n$: a given pair has $2(n-2)$ neighbours for $\sim$ and $\binom{n-2}2$ for $\perp$. The two kinds can therefore contribute to the total at the same order, and each row of $\bar C$ sums to at most $2a+b/2=\sum_{i\ge2}|\beta_i|(w_i+b_i)=\alpha$. The same holds for the columns, since $\bar C$ is symmetric.
\end{proof}

\paragraph{From influences to the spectral gap.} The condition $\alpha<1$ now acquires a dynamical meaning. Run the dynamics from two graphs that differ at a single pair $f$, with the same random choices. At each step the difference disappears if $f$ is the pair selected, which happens with probability $1/N$, while a new difference may appear at another pair, with total probability at most $\alpha/N$ by Lemma~\ref{lem:influence}. On average, differences disappear faster than they are created, whatever the signs of the coefficients. This contraction bounds the spectral gap, and the gap bounds variances through~\eqref{eq:dirichlet}.

\begin{proposition}[Wu's Poincar\'e inequality and the spectral gap]\label{prop:poincare}
	For every $F$,
	\begin{equation}\label{eq:poincare}
		\Var F\le\frac{1}{1-\alpha}\sum_e\E\big[q_e(d_eF)^2\big]\le\frac{1}{4(1-\alpha)}\sum_e\E\big[(d_eF)^2\big].
	\end{equation}
	Consequently, every eigenvalue $\xi$ of $P$ with a nonconstant eigenfunction satisfies $\xi\le1-(1-\alpha)/N$.
\end{proposition}

\begin{proof}
	This is a theorem of Wu \cite[Theorem~2.1]{Wu06}, applied with the metric $\ind\{x\ne x'\}$ on $\{0,1\}$. The coefficients of Dobrushin's interdependence matrix are then the numbers $C_{ef}$ of Lemma~\ref{lem:influence}, and the theorem requires that the spectral radius of this matrix be less than one. By Lemma~\ref{lem:influence} its rows sum to at most $\alpha$, so the spectral radius is at most $\alpha<1$. The conditional variance of $F$ given the coordinates other than $e$ is $q_e(d_eF)^2$, so the theorem gives the first inequality in~\eqref{eq:poincare}, and $q_e\le1/4$ gives the second.
	
	For the eigenvalues, let $PF=\xi F$ with $F$ nonconstant. Since $-L=N(I-P)$, the identity~\eqref{eq:dirichlet} with $G=F$ shows that the sum in the middle of~\eqref{eq:poincare} is $N(1-\xi)\,\E F^2$. It is positive by~\eqref{eq:poincare}, so $\xi\ne1$, hence $\E F=0$ by stationarity and $\Var F=\E F^2$. Now~\eqref{eq:poincare} reads $1-\alpha\le N(1-\xi)$.
\end{proof}

\paragraph{From variances to covariances.} The Poincar\'e inequality controls one function at a time. We also need to know how weakly two functions depend on each other when they look at different pairs, for instance the indicators of two edges. An influence can travel from $e$ to $g$ directly, or through a chain of intermediate pairs, and the total effect of all chains is measured by the Neumann series $I+\bar C+\bar C^2+\cdots=(I-\bar C)^{-1}$, which converges because $\alpha<1$. Since $\bar C$ depends only on whether two pairs are equal, adjacent or disjoint, this inverse can be computed exactly. For a function $F$ write $\delta_eF=\sup_y|d_eF(y)|$ for its oscillation in the coordinate $e$.

\begin{lemma}[Covariances]\label{lem:cov}
	Let $R=(I-\bar C)^{-1}$. For all functions $F,G\colon\{0,1\}^{E_n}\to\mathbb{R}$,
	\[
	|\Cov(F,G)|\le\frac14\sum_{e,g}R_{eg}\,\delta_eF\,\delta_gG .
	\]
	Moreover $R=(\omega+f(2))I+f(1)A_1+f(0)A_2$ with
	\[
	f(t)=\frac{u-\omega}{N}+\frac{(v_1-\omega)(t-4/n)}{n-2},
	\]
	where
	\[
	u=\frac{1}{1-2(n-2)\frac an-\binom{n-2}2\frac{b}{n^2}},\qquad
	v_1=\frac{1}{1-(n-4)\frac an+(n-3)\frac{b}{n^2}},\qquad
	\omega=\frac{1}{1+\frac{2a}n-\frac{b}{n^2}},
	\]
	so that the three coefficients of $R$ are $1+O(1/n)$, $O(1/n)$ and $O(1/n^2)$. In particular, for a finite set $S$ of pairs let $Y_S=\prod_{e\in S}Y_e$, the indicator that all pairs of $S$ are edges. If $S$ and $S'$ are finite sets of pairs, then $|\Cov(Y_S,Y_{S'})|$ is $O(1)$ if $S\cap S'\ne\emptyset$, $O(1/n)$ if $S\cap S'=\emptyset$ but some pair of $S$ shares a vertex with some pair of $S'$, and $O(1/n^2)$ if $S$ and $S'$ are vertex-disjoint, with constants depending on $|S|$ and $|S'|$.
\end{lemma}

\begin{proof}
	The first inequality is F\"ollmer's covariance estimate \cite{Fo82}: it holds with the matrix $\sum_{t\ge0}C^t$ in place of $R$, where $C=(C_{ef})$. By Lemma~\ref{lem:influence}, $C\le\bar C$ entrywise, so this matrix is at most $\sum_{t\ge0}\bar C^t=R$ entrywise.
	
	It remains to compute $R$. The matrices $I,A_1,A_2$ span the Bose--Mesner algebra \cite{BM59} of the Johnson scheme $J(n,2)$ \cite{BCN89,De73}, so they have common eigenspaces, which we find from the incidence between pairs and vertices. Let $U_0$ be the $N\times n$ incidence matrix of pairs and vertices, and $J$ an all-ones matrix. Then $U_0U_0^T=2I+A_1$, $U_0^TU_0=(n-2)I+J$ and $A_2=J-I-A_1$. The eigenspaces are the constants, the image under $U_0$ of the vectors with zero sum, and the orthogonal complement of these two, of dimensions $1$, $n-1$ and $N-n$. On them $(A_1,A_2)$ acts as $\big(2(n-2),\binom{n-2}2\big)$, $\big(n-4,-(n-3)\big)$ and $(-2,1)$, so $R$ acts as $u$, $v_1$ and $\omega$. The projection onto the middle space is $E_1=U_0(I-J/n)U_0^T/(n-2)$, and its entry for two pairs with $t$ common vertices is $(t-4/n)/(n-2)$. Writing $R=\omega I+(u-\omega)J/N+(v_1-\omega)E_1$ gives the formula for $R$.
	
	The orders of the coefficients can now be read off. The quantities $u,v_1,\omega$ are bounded because $2(n-2)a/n+\binom{n-2}2b/n^2\le\alpha<1$, and $\omega=1+O(1/n)$. Hence $f(2)$ and $f(1)$ are $O(1/n)$ and $f(0)$ is $O(1/n^2)$. Finally, apply the first claim to the functions $F=Y_S$ and $G=Y_{S'}$. Changing $y_e$ can change $Y_S$ only if $e\in S$, so $\delta_eY_S\le\ind\{e\in S\}$. Hence $|\Cov(Y_S,Y_{S'})|$ is at most $\frac14\sum_{e\in S,\,g\in S'}R_{eg}$, and the three cases correspond to the three coefficients of $R$.
\end{proof}

Lemma~\ref{lem:cov} combines F\"ollmer's estimate with the exact inverse of the influence majorant. It bounds absolute values only; signed limits require the drift identities of Section~\ref{sec:patterns}.

\paragraph{The mean edge density.} We can now justify the heuristic of Section~\ref{sec:setting}, by which the edge density is the fixed point $\rho$ of the mean-field map $\varphi$. Since distinct pairs are almost uncorrelated, the local field $J_e$ has mean close to $2\Phi(\widetilde p)$, where $\widetilde p$ is the true edge density. By the Poincar\'e inequality $J_e$ fluctuates little around this mean. Taking expectations in $\pi_e=\sigma(J_e)$ then shows that $\widetilde p$ almost solves the equation $x=\varphi(x)$, and since $\varphi$ is a contraction, an approximate solution must be close to the exact one.

\begin{lemma}[Mean edge density]\label{lem:mean}
	Part~(a) of Theorem~\ref{th:edges} holds, and $\E Y_S=\widetilde p^{|S|}+O(1/n)$ for every finite set $S$ of pairs. Fix $K_0$ and let $|p-\rho|\le K_0/n$. With $X_e=Y_e-p$, every nonempty finite set $S$ of pairs satisfies $\E\prod_{e\in S}X_e=O(1/n)$.
\end{lemma}

\begin{proof}
	We begin with the products $Y_S$. For $e\in S$, Lemma~\ref{lem:cov} applied to the sets $\{e\}$ and $S\setminus\{e\}$, which are disjoint, gives $\E Y_S=\E Y_e\,\E Y_{S\setminus\{e\}}+O(1/n)$. By exchangeability $\E Y_e=\widetilde p$, and induction on $|S|$ gives the second claim.
	
	We use it to compute the mean of the local field. Counting the injective images through $e$,
	\[
	\E J_e=\sum_i\beta_in^{2-v_i}\,2e_i\,\ff{(n-2)}{v_i-2}\big(\widetilde p^{e_i-1}+O(1/n)\big)=2\Phi(\widetilde p)+O(1/n).
	\]
	For its fluctuations, the proof of Lemma~\ref{lem:influence} gives $|d_gJ_e|\le4a/n$ for the $2(n-2)$ pairs $g\sim e$ and $|d_gJ_e|\le4b/n^2$ for the $\binom{n-2}2$ pairs $g\perp e$, so $\Var J_e=O(1/n)$ by~\eqref{eq:poincare}.
	
	Now we take expectations in $\pi_e=\sigma(J_e)$. Since $|\sigma''|\le1/(6\sqrt3)$, Taylor's formula gives $|\E\pi_e-\sigma(\E J_e)|\le\Var J_e/10$. As $\E\pi_e=\widetilde p$, we get $\widetilde p=\varphi(\widetilde p)+O(1/n)$. Finally, $\rho=\varphi(\rho)$ and $|\varphi'|\le\alpha<1$ imply $|\widetilde p-\rho|\le(1-\alpha)^{-1}|\widetilde p-\varphi(\widetilde p)|=O(1/n)$, which is part~(a) of Theorem~\ref{th:edges}. The last claim follows by expanding $\prod_{e\in S}(Y_e-p)$ and using $\widetilde p-p=O(1/n)$: the leading terms add up to $(\widetilde p-p)^{|S|}$, and the rest is $O(1/n)$.
\end{proof}

The signs of the coefficients played no role in this section: they enter only through absolute values, in the bound $|\varphi'|\le\alpha$ and in the influences of Lemma~\ref{lem:influence}. This is what makes the argument work for mixed signs.

\section{Centred patterns and drift identities}\label{sec:patterns}

\paragraph{Conventions.} In this section we fix $K_0$ and a number $p$ with $|p-\rho|\le K_0/n$; later $p=\rho$, or $p=m/N$ with $|m-N\rho|\le Kn$, for which $K_0=4K$ suffices. Put $X_e=Y_e-p$; then $X_e^2=q+(1-2p)X_e$. For random variables $\xi=\xi_n$ and numbers $c_n>0$ we write $\xi=O_s(c_n)$ if for every $s\ge1$ there is $C_s$ with $\norm\xi_s\le C_sc_n$. A ring denotes centring: $\ct F=F-\E F$. We use H\"older's inequality \cite{HLP52} to multiply a bounded number of such estimates.

\subsection{Moment bounds}

\begin{lemma}[$L^s$ Poincar\'e inequality]\label{lem:lp}
For $s=2^j$, $j\ge1$, and every $F$,
\[
 \norm{\ct F}_s\le C_s\Big(\sum_e\norm{d_eF}_s^2\Big)^{1/2}.
\]
\end{lemma}

\begin{proof}
For $s=2$ this is~\eqref{eq:poincare}. Let $s\ge4$ and $\Gamma=(\sum_e\norm{d_eF}_s^2)^{1/2}$. Apply~\eqref{eq:poincare} to $G=|\ct F|^{s/2}$. By the mean value theorem $|d_eG|\le\frac s2|d_eF|\,M_e^{s/2-1}$, where $M_e$ is the larger of $|\ct F(y^{e1})|$ and $|\ct F(y^{e0})|$. Since $\pi_e\in[c_0,1-c_0]$, $\E M_e^{r}\le c_0^{-1}\E|\ct F|^{r}$ for every $r$. H\"older's inequality with exponents $s/2$ and $s/(s-2)$ gives
\[
 \norm{\ct F}_s^s=\Var G+\norm{\ct F}_{s/2}^s\le\norm{\ct F}_{s/2}^s+C_s\Gamma^2\norm{\ct F}_s^{s-2}.
\]
By induction $\norm{\ct F}_{s/2}\le C_{s/2}\Gamma$, since $\norm{\cdot}_{s/2}\le\norm\cdot_s$. If $x=\norm{\ct F}_s/\Gamma\ge1$, then $x^s\le(C_{s/2}^s+C_s)x^{s-2}$, so $x$ is bounded.
\end{proof}

Since we only use bounds valid for all orders, Lemma~\ref{lem:lp} for dyadic $s$ suffices. For a set $J$ of pairs write $d_J=\prod_{e\in J}d_e$.

\begin{lemma}[Polynomials]\label{lem:chaos}
Let $F$ be a multilinear polynomial in the variables $Y_e$ of degree at most $D_0$. Then
\[
 \norm{\ct F}_s\le C_{s,D_0}\sum_{j=1}^{D_0}\Big(\sum_{|J|=j}|\E\,d_JF|^2\Big)^{1/2}.
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:lp} to $F$, split $d_eF=\E d_eF+\ct{(d_eF)}$, use Minkowski's inequality in $\ell^2$, and apply Lemma~\ref{lem:lp} again to each $d_eF$. Repeated differences in the same coordinate vanish, each set $J$ arises from $|J|!$ orders, and after $D_0$ steps the differences are constant.
\end{proof}

\begin{definition}[Patterns and their averages]\label{def:pattern}
	A \emph{pattern} is a finite simple graph $\mathfrak P$ of one of two kinds. In a pattern \emph{without roots} all vertices are free. In a \emph{rooted} pattern two vertices, not adjacent in $\mathfrak P$, are the roots, and the others are free. In both kinds there are $r\ge1$ free vertices, and each of them lies on an edge of $\mathfrak P$.
	
	The roots of a rooted pattern are placed at two given distinct vertices $i,j\in[n]$ and stay there, while the free vertices move. The average of the pattern is
	\[
	A_{\mathfrak P}=n^{-r}\sum_{\iota}\prod_{uv\in E(\mathfrak P)}X_{\iota(u)\iota(v)},
	\]
	where $\iota$ runs over the injective maps of the free vertices into $[n]\setminus\{i,j\}$, extended to the roots by their placement. For a pattern without roots, $\iota$ runs over the injective maps of all vertices into $[n]$. The pairs in a product are distinct, and in the rooted case none of them equals $ij$.
\end{definition}

For example, a single edge without roots has $r=2$, and its average is $2n^{-2}\sum_eX_e=2n^{-2}(M-Np)$. The path $i$--$z$--$j$ with roots $i,j$ and free vertex $z$ has $r=1$, and its average is $n^{-1}\sum_{z\ne i,j}X_{iz}X_{jz}$, the analogue, for the centred variables, of the number of common neighbours of $i$ and $j$.

The next lemma says how large these averages are. If the variables $X_e$ were independent, an average over $r$ free vertices would fluctuate on the scale $n^{-r/2}$. The weak dependence between the edges adds a second term, which depends only on whether the pattern has roots.

\begin{lemma}[Averages of patterns]\label{lem:patterns}
	Let $\mathfrak P$ be a pattern with $r$ free vertices. Then $\E A_{\mathfrak P}=O(1/n)$, and the centred average satisfies
	\[
	\ct A_{\mathfrak P}=
	\begin{cases}
		O_s\big(n^{-r/2}+n^{-2}\big) & \text{if $\mathfrak P$ has no roots},\\
		O_s\big(n^{-r/2}+n^{-3/2}\big) & \text{if $\mathfrak P$ has two roots}.
	\end{cases}
	\]
	In particular, if $\mathfrak P$ has two roots and $r\ge2$ free vertices, then $A_{\mathfrak P}=O_s(1/n)$.
\end{lemma}

\begin{proof}
	The mean is $O(1/n)$ by Lemma~\ref{lem:mean}. For the centred average we apply Lemma~\ref{lem:chaos}, which requires the size of $\E d_JA_{\mathfrak P}$ for every nonempty set $J$ of pairs.
	
	Fix such a set $J$. Then $\E d_JA_{\mathfrak P}$ is $n^{-r}$ times a sum over the maps $\iota$ whose image contains $J$, and each term is the expectation of the product of the $X_g$ over the image pairs $g$ not in $J$. By Lemma~\ref{lem:mean} this expectation is $O(1/n)$ if some pair remains, and it equals $1$ if none does. The set $J$ is the image of a selection of edges of $\mathfrak P$. Let $b'$ be the number of free vertices on the selected edges. The set $J$ fixes the images of these $b'$ vertices up to a bounded number of choices, so $O(n^{r-b'})$ maps contribute, and there are $O(n^{b'})$ such sets $J$.
	
	If only some of the edges are selected, then $|\E d_JA_{\mathfrak P}|\le Cn^{-b'-1}$, and these sets contribute $O(n^{b'/2}\,n^{-b'-1})=O(n^{-1-b'/2})$ to the bound of Lemma~\ref{lem:chaos}. If all edges are selected, then $b'=r$ and $|\E d_JA_{\mathfrak P}|\le Cn^{-r}$, and the contribution is $O(n^{r/2}\,n^{-r})=O(n^{-r/2})$.
	
	It remains to bound $b'$ from below. Without roots, both ends of a selected edge are free, so $b'\ge2$ and the first contribution is $O(n^{-2})$. With two roots, every edge has at least one free end, because the roots are not adjacent, so $b'\ge1$ and the first contribution is $O(n^{-3/2})$. This proves the two cases. If $\mathfrak P$ has two roots and $r\ge2$, both terms are $O(1/n)$, and so is the mean.
\end{proof}

\paragraph{Products of averages.} We multiply a bounded number of averages with the same roots and sum over the ordered root pairs $(i,j)$. We split the sum according to which free vertices of different factors are placed at the same vertex of $[n]$; each such identification costs a factor $1/n$ in the normalization. After identifications, squared variables are reduced with $X_e^2=q+(1-2p)X_e$. The result is a bounded combination of averages of merged patterns, in which some vertices may no longer lie on an edge; such a vertex contributes only a bounded deterministic factor after summation. We call the vertices that lie on an edge \emph{active}. Summing a rooted average over the ordered root pairs and dividing by $n^2$ gives an unrooted average in which the roots become free vertices, active or not. A sum over the pairs $e=\{i,j\}$ of a quantity symmetric in $i$ and $j$ is half of the sum over ordered root pairs. All of this applies equally to disconnected patterns.

\subsection{The local field}
For $e=ij$ define
\[
 R_e=\sum_{g\sim e}X_g,\qquad B_e=\sum_{z\ne i,j}X_{iz}X_{jz},\qquad F_e=J_e-\logit p,\qquad \delta^*_e=\pi_e-p .
\]
By Lemma~\ref{lem:patterns}, $R_e$ and $B_e$ are $O_s(\sqrt n)$.

In ferromagnetic models, approximations of the local field by the two-stars and triangles through $e$ were used in \cite{FLSW} and, for a wider range of parameters, in \cite[Section~4]{Win26}.

\begin{lemma}[Field expansion]\label{lem:field}
The field $F_e$ is a deterministic number $\kappa=O(1/n)$ plus a linear combination, with bounded deterministic coefficients, of finitely many averages of patterns rooted at the endpoints of $e$; a pattern with $r$ free vertices appears with weight $O(1)$ in front of $A_{\mathfrak P}$. Moreover
\begin{equation}\label{eq:field}
 \delta^*_e=\frac{a_*}{n}R_e+\frac{\gamma_n}{n}B_e+O_s(n^{-1}),\qquad F_e=O_s(n^{-1/2}),
\end{equation}
where
\[
 \gamma_n=6q\sum_{i}\beta_it_i\,\frac{\ff{(n-3)}{v_i-3}}{n^{v_i-3}}\,p^{e_i-3}=\gamma+O(1/n).
\]
\end{lemma}

\begin{proof}
Write $J_e=\sum_i\beta_in^{2-v_i}\sum_\iota\prod_g(p+X_g)$, the inner sum over injective maps $\iota$ of $H_i$ whose image contains $e$, and the product over the other image pairs. Expand the products and group the terms by the configuration of the chosen pairs relative to the endpoints of $e$. The empty choice gives $2\Phi(p)+O(1/n)$, and $2\Phi(p)-\logit p=2\Phi(p)-2\Phi(\rho)-(\logit p-\logit\rho)=O(1/n)$. A configuration with $r$ free vertices has, for each placement of them, $O(n^{v_i-2-r})$ completions, so its total weight is $O(n^{-r})$, which is the normalization of $A_{\mathfrak P}$.

With one free vertex $z$ there are two configurations: a single pair $iz$ or $jz$, and the path $iz,jz$, which closes a triangle with $e$. A single adjacent pair arises from maps sending an ordered pair of adjacent edges of $H_i$ onto $(e,iz)$, so its coefficient is
\[
 \sum_i\beta_in^{2-v_i}\,2w_i\ff{(n-3)}{v_i-3}p^{e_i-2}=\frac{2\Psi(p)}{n}+O(n^{-2}).
\]
The path arises from maps sending a triangle of $H_i$ onto the triangle $\{e,iz,jz\}$, in $6t_i$ ways, so its coefficient is $\gamma_n/(qn)$. The single pairs add up to $R_e$ and the paths to $B_e$. All configurations with $r\ge2$ free vertices are $O_s(1/n)$ by Lemma~\ref{lem:patterns}. Hence $F_e=O_s(n^{-1/2})$, and Taylor's formula $\sigma(\logit p+x)=p+qx+O(x^2)$ gives~\eqref{eq:field}.
\end{proof}

The term $\gamma_nB_e/n$ is of the same order $n^{-1/2}$ as $a_*R_e/n$ and cannot be absorbed into the error. For $f=ij$ put $T_f=B_f/n$.

\begin{lemma}[Two regressions]\label{lem:regression}
For every pair $f$,
\begin{equation}\label{eq:localL}
 LX_f=-X_f+\delta^*_f,\qquad LT_f=-2T_f+O_s(n^{-1}).
\end{equation}
\end{lemma}

\begin{proof}
The generator acts on a multilinear monomial by replacing one factor $X_g$ at a time with $\delta^*_g-X_g$. This gives the first identity, and $LT_f=-2T_f+n^{-1}\sum_z(\delta^*_{iz}X_{jz}+X_{iz}\delta^*_{jz})$. Insert~\eqref{eq:field}. The error term contributes $O_s(n^{-1})$. In the double sums coming from $R_{iz}$ and $B_{iz}$, a summation vertex equal to $j$ produces a factor $X_{jz}^2$ and costs $O(1/n)$ by counting, and the pair $ij$ itself, which occurs in $R_{iz}$, contributes $X_{ij}\cdot n^{-2}\sum_zX_{jz}=O_s(n^{-3/2})$. The remaining terms are averages of patterns rooted at $i,j$ with two free vertices, which are $O_s(n^{-1})$ by Lemma~\ref{lem:patterns}.
\end{proof}

\subsection{Products on four or more vertices}

\begin{lemma}\label{lem:four}
If a nonempty finite set $S$ of pairs spans at least four vertices, then $\E\prod_{e\in S}X_e=O(n^{-2})$.
\end{lemma}

\begin{proof}
Fix $e=ij\in S$. Let $G$ be the average of $\prod_{g\in S\setminus\{e\}}X_g$ over all injective placements of the vertices of $S$ other than $i,j$ into $[n]\setminus\{i,j\}$, normalized to a probability average. There are $r\ge2$ such vertices and each lies on a pair of $S\setminus\{e\}$, so $\norm G_2=O(1/n)$ by Lemma~\ref{lem:patterns}. By exchangeability of $\mu$ under vertex permutations, $\E\prod_{g\in S}X_g=\E[X_eG]$. We show that $z_f:=\E[X_fG]$ is $O(n^{-2})$ for every pair $f$.

First, for every pair $f$,
\begin{equation}\label{eq:twoforcings}
 |\E[(-LX_f)G]|+|\E[(-LT_f)G]|=O(n^{-2}).
\end{equation}
We use that $\E[q_gP_0]=O(1/n)$ for every fixed nonempty product $P_0$ of distinct centred variables not involving $g$: indeed $\E P_0=O(1/n)$, and $\Cov(q_g,P_0)=O(1/n)$ by Lemma~\ref{lem:cov}, since the oscillations of $q_g$ are $O(1/n)$ and $O(1/n^2)$ by Lemma~\ref{lem:influence} and the columns of $R$ have bounded sums. By~\eqref{eq:dirichlet}, $\E[(-LX_f)G]=\E[q_f\,d_fG]$. The difference $d_fG$ averages the remaining product over the placements whose image contains $f$. This forces a placement of one free vertex, at relative cost $O(1/n)$, or of two, at cost $O(n^{-2})$. When one is forced, at least one factor remains, so the expectation is $O(1/n)\cdot O(1/n)$.

For the second term, $d_gT_f=X_l/n$ if $g\sim f$, where $l$ completes the triangle on $f$ and $g$, and $d_gT_f=0$ otherwise. So $\E[(-LT_f)G]=n^{-1}\sum_{g\sim f}\E[q_gX_l\,d_gG]$. Forcing $g$ costs $O(1/n)$. If $l$ is one of the remaining factors, reduce $X_l^2$. Every term that is not constant gains $O(1/n)$ in expectation. A constant arises only if $S\setminus\{e\}$ consists of the preimages of $g$ and $l$ and both are forced, which fixes all $r\ge2$ free vertices and has relative cost $O(n^{-2})$. Each of the $2(n-2)$ terms is therefore $O(n^{-2})$, and the prefactor $1/n$ gives~\eqref{eq:twoforcings}.

By~\eqref{eq:localL} and Cauchy--Schwarz,
\[
 \E[T_fG]=\tfrac12\E[(-LT_f)G]+O(\norm{G}_2/n)=O(n^{-2}).
\]
By~\eqref{eq:localL} again, $\E[X_fG]=\E[\delta^*_fG]+\E[(-LX_f)G]$. Substituting~\eqref{eq:field} and using Cauchy--Schwarz for the error term,
\[
 z_f=\frac{a_*}{n}\sum_{g\sim f}z_g+O(n^{-2})
\]
uniformly in $f$. Since $2|a_*|\le\alpha<1$, taking the maximum over $f$ gives $\max_f|z_f|=O(n^{-2})$.
\end{proof}

Consequently, an unrooted average of a pattern with at least four active vertices is $O_s(n^{-2})$, including its mean. An unrooted average with two or three active vertices has mean $O(1/n)$ and is $O_s(1/n)$ after centring.

\subsection{Drift identities}
Let $M_p=\sum_eX_e=M-Np$, $U=\sum_{\{e,f\}:e\sim f}X_eX_f$ and $T=\sum X_eX_fX_g$, the last sum over the triangles $\{e,f,g\}$ of $K_n$. By Lemmas~\ref{lem:mean}, \ref{lem:patterns} and~\ref{lem:four}, $M_p=O_s(n)$, $U,T=O_s(n^2)$ and $\ct U,\ct T=O_s(n^{3/2})$. Counting common neighbours gives $A_1^2=2(n-2)I+(n-2)A_1+4A_2$, and with $\sum_eX_e^2=Nq+(1-2p)M_p$,
\begin{equation}\label{eq:r2}
 \sum_eR_e^2=(2n-8)\sum_eX_e^2+(2n-12)U+4M_p^2=2n(Nq+U)+O_s(n^2).
\end{equation}

\begin{lemma}[Drifts]\label{lem:drifts}
There are bounded deterministic numbers $\lambda_U,\lambda_T$ such that
\begin{align}
 LU&=-2(1-a_*)U+2a_*Nq+O_s(n),\label{eq:udrift}\\
 LT&=-3T+3\E T+O_s(n),\label{eq:tdrift}
\end{align}
and, for $p=\rho$,
\begin{equation}\label{eq:mdrift}
 LM=-d\,(M-\E M)+\frac{\lambda_U}{n}\ct U+\frac{\lambda_T}{n}\ct T+O_s(1).
\end{equation}
In particular, with $U_*=Nq(\tau-1)=2Nq^2\Psi(p)\tau$,
\begin{equation}\label{eq:ustar}
 \E U=U_*+O(n),\qquad U-U_*=O_s(n^{3/2}).
\end{equation}
\end{lemma}

\begin{proof}
\emph{The two-star drift.} As in the proof of Lemma~\ref{lem:regression}, $LU=-2U+\sum_eR_e\delta^*_e$. We show
\begin{equation}\label{eq:signed}
 \sum_eR_e\delta^*_e=\frac{a_*}{n}\sum_eR_e^2+O_s(n),
\end{equation}
which together with~\eqref{eq:r2} gives~\eqref{eq:udrift}. Expand $\delta^*_e=qF_e+\frac12q(1-2p)F_e^2+O(|F_e|^3)$. The cubic remainder times $R_e$ is $O_s(n^{-1})$ for each pair, $O_s(n)$ in total. Write $\sum_eR_e(\cdot)=Nn\cdot N^{-1}\sum_e(R_e/n)(\cdot)$; it suffices to show that the averages of the remaining terms are $O_s(n^{-2})$.

In the linear term keep the single-adjacent-pair part of $F_e$; with its exact coefficient it gives $(a_*/n)\sum_eR_e^2$ up to $O(n^{-2})\sum_eR_e^2=O_s(n)$. The constant $\kappa$ gives $q\kappa\sum_eR_e=2(n-2)q\kappa M_p=O_s(n)$. For every other pattern of the field, consider the product of $R_e/n=n^{-1}\sum_w(X_{iw}+X_{jw})$ with it. If $w$ is a new vertex, the product has at least four active vertices: for a single disjoint pair these are its two endpoints, $w$ and a root; for the closing path both roots, $z$ and $w$; for patterns with $r\ge2$ free vertices, these, $w$ and a root. Its average over $e$ is $O_s(n^{-2})$ by Lemma~\ref{lem:four}. If $w$ coincides with a free vertex of the pattern, the normalization loses $1/n$, and after reduction the merged pattern is not constant unless the pattern was a single adjacent pair, which we kept. A nonconstant average is $O_s(1/n)$, so these terms are $O_s(n^{-2})$ as well.

In the quadratic term, if one factor $F_e$ contributes $\kappa$, the term is at most $O(1/n)\cdot O_s(n^{-1/2})\cdot O_s(n^{-1/2})$ after the normalization. Otherwise there are three nonempty patterns, $R_e/n$ and two from the field. With all free vertices distinct there are at least three free vertices and an active root, so four active vertices. If exactly two of the patterns share a vertex, the third keeps a pair through a new vertex, so the reduced average is not constant and is $O_s(1/n)$, and the identification costs $1/n$. Two or more identifications cost $O(n^{-2})$ outright. This proves~\eqref{eq:signed}. Taking expectations in~\eqref{eq:udrift}, $\E LU=0$ gives $\E U=a_*Nq/(1-a_*)+O(n)=U_*+O(n)$, and $\ct U=O_s(n^{3/2})$ gives~\eqref{eq:ustar}.

\emph{The triangle drift.} Similarly $LT=-3T+\sum_eB_e\delta^*_e$. Here the remainder after the linear Taylor term, times $B_e$, would be too large, so we keep the quadratic term; the cubic remainder is $O_s(n)$ in total. In the averages of $(B_e/n)$ times one or two field patterns, $B_e/n$ makes both roots and its free vertex active. A new nonconstant field pattern adds an active vertex, giving four. An identification or a field constant costs $1/n$, and the centred merged average is $O_s(1/n)$. Hence $\sum_eB_e\delta^*_e-\E\sum_eB_e\delta^*_e=O_s(n)$, and $\E LT=0$ gives~\eqref{eq:tdrift}.

\emph{The edge drift.} Here $LM=-M_p+\sum_e\delta^*_e$. Expand $\delta^*_e$ to third order in $F_e$; the remainder is $O_s(n^{-2})$ per pair and $O_s(1)$ in total. Now the normalizing factor is only $N$, so after centring we need averages of size $O_s(n^{-2})$. Identifications and field constants give centred averages of order $n^{-1}\cdot n^{-1}$, and products with at least four active vertices are $O_s(n^{-2})$. What remains, without identifications or constants, are products whose active vertices number two or three: a single pair, a two-star or a triangle. The single pairs give a multiple of $M_p$. Its coefficient is found by setting all $X_f$ equal to a variable $x$ and taking the coefficient of $x$ in $N^{-1}\sum_e\delta^*_e$, which is $q$ times the derivative at $x=0$ of $\sum_i\beta_in^{2-v_i}2e_i\ff{(n-2)}{v_i-2}(p+x)^{e_i-1}$, that is, $2q\Phi'(p)+O(1/n)$. At $p=\rho$ this is $\varphi'(\rho)+O(1/n)$, and $O(1/n)\ct M_p=O_s(1)$. The two-star and triangle terms are multiples $h_2\ct U$ and $h_3\ct T$, where $h_2$ and $h_3$ are the total coefficients of a fixed two-star and a fixed triangle. A fixed two-star receives coefficient $O(1/n)$ from its closing pair, $O(n^{-2})$ from each of the $O(n)$ pairs meeting it in one vertex, and $O(n^{-3})$ from each of the $O(n^2)$ pairs disjoint from it, so $h_2=O(1/n)$; likewise $h_3=O(1/n)$. Put $\lambda_U=nh_2$ and $\lambda_T=nh_3$. Since $\ct M_p=M-\E M$, this proves~\eqref{eq:mdrift}.
\end{proof}

\section{The edge count}\label{sec:edges}

In this section $p=\rho$, so $q=q_\rho$, and $X_e=Y_e-\rho$.

\subsection{Move probabilities}
Let $Q_+=N^{-1}\sum_e(1-Y_e)\pi_e$ and $Q_-=N^{-1}\sum_eY_e(1-\pi_e)$ be the probabilities that one Glauber step increases or decreases $M$, and $Q_{++}$, $Q_{--}$ the probabilities that the next two steps both increase, or both decrease, $M$. By stationarity $\E Q_+=\E Q_-=:q_1$, and conditioning on the other coordinates gives $q_1=\E q_e=\widetilde p(1-\widetilde p)-\Var\pi_e=q+O(1/n)$. Changing one coordinate $g$ changes $Q_\pm$ by at most $(1+\sum_eC_{eg})/N\le(1+\alpha)/N$, so Lemma~\ref{lem:lp} gives
\begin{equation}\label{eq:qpm}
 Q_\pm-q_1=O_s(n^{-1}),\qquad |Q_{\pm\pm}-Q_\pm^2|\le(1+\alpha)/N,
\end{equation}
the second because after one increase the next increase probability differs from $Q_+$ by at most $(1+\alpha)/N$.

\subsection{Smoothness of the law of the edge count}\label{sec:smooth}
The Glauber dynamics is reversible. Given the current graph, $Q_+$ and $Q_-$ are the probabilities that its next step increases or decreases $M$, and $Q_{++}$ and $Q_{--}$ are the probabilities that its next two steps both do so. Two theorems of R\"ollin and Ross \cite[Theorems~3.6 and~3.7]{RR15} bound the first and second differences of the law of $M$ in terms of them:
\[
 \sum_i\big|\Prb(M=i+1)-\Prb(M=i)\big|\le\frac1{q_1}\Big(\sqrt{\Var Q_+}+\sqrt{\Var Q_-}\Big)
\]
and, for $\mathcal S(M):=\sum_i\big|\Prb(M=i+2)-2\Prb(M=i+1)+\Prb(M=i)\big|$,
\[
 \mathcal S(M)\le\frac1{q_1^2}\Big(2\Var Q_++2\Var Q_-+\E\big|Q_{++}-Q_+^2\big|+\E\big|Q_{--}-Q_-^2\big|\Big).
\]
Since $q_1=q+O(1/n)$ is bounded below for large $n$, \eqref{eq:qpm} shows that the two right sides are $O(1/n)$ and $O(n^{-2})$. No point probability exceeds the first sum, so
\begin{equation}\label{eq:atom}
 \sup_i\Prb(M=i)=O(1/n),
\end{equation}
and the second bound reads
\begin{equation}\label{eq:smooth}
 \mathcal S(M)=O(n^{-2}).
\end{equation}

\subsection{The Stein equation}
For $h$ one-Lipschitz, or $h=\ind\{\cdot\le t\}$, let $h_0=h-\E h(Z)$ and
\[
 f(x)=e^{x^2/2}\int_{-\infty}^xh_0(y)e^{-y^2/2}\,dy,\qquad f'(x)=xf(x)+h_0(x).
\]
Then $f$ and $f'$ are bounded by absolute constants, and for Lipschitz $h$ the derivative $f'$ is Lipschitz with an absolute constant \cite[Chapter~2]{CGS11}. Consequently, for $|u|\le1$,
\begin{equation}\label{eq:steinreg}
 |f(x+u)-f(x)-uf'(x)|\le C|u|\big((1+|x|)|u|+\ind\{|x-t|\le|u|\}\big),
\end{equation}
where the indicator is present only for $h=\ind\{\cdot\le t\}$.

\subsection{Proof of Theorem~\ref{th:edges}}\label{sec:proofedges}
Part~(a) is Lemma~\ref{lem:mean}. For~(b) define the corrected observable
\[
 V=M+\frac{\lambda_U}{2(1-a_*)n}\,U+\frac{\lambda_T}{3n}\,T .
\]
By Lemma~\ref{lem:drifts}, $-LV=d\,(M-\bar m)+O_s(1)$. Moreover $d_eU=R_e$ and $d_eT=B_e$, so $d_eV=1+O_s(n^{-1/2})$ and $|d_eV|\le C$. We claim
\begin{equation}\label{eq:noise}
 \sum_eq_e\,d_eV=Nq+O_s(n).
\end{equation}
Indeed $\E\sum_e(q_e-q)=O(n)$, and $\sum_eq_e$ changes by $O(1)$ when one coordinate changes, so it is $\E\sum_eq_e+O_s(n)$ by Lemma~\ref{lem:lp}. Next $\sum_eR_e=2(n-2)M_p$ and $\sum_eB_e=U$, so $q\sum_e(d_eV-1)=O_s(n)$, and $\sum_e(q_e-q)(d_eV-1)=O_s(n)$ by H\"older, since $q_e-q=O_s(n^{-1/2})$ by~\eqref{eq:field}.

Pairing $-LV$ with $M-\bar m$ in~\eqref{eq:dirichlet} gives $d\Var M+O(\norm{M-\bar m}_2)=\sum_e\E[q_e\,d_eV]=Nq+O(n)$. Since $\norm{M-\bar m}_2=O(n)$ by~\eqref{eq:poincare}, $\Var M=v+O(n)$.

Let $Z_0=(M-\bar m)/\sqrt v$ and let $f$ solve the Stein equation for a test $h$. By~\eqref{eq:dirichlet} applied to $-LV$ and $f(Z_0)$,
\[
 \E[Z_0f(Z_0)]=\frac{1}{d\sqrt v}\sum_e\E\big[q_e\,d_eV\,d_ef(Z_0)\big]+O(n^{-1}).
\]
The two values of $Z_0$ in $d_ef(Z_0)$ differ by $v^{-1/2}$, and $Z_0$ is one of them. By~\eqref{eq:steinreg}, the variance bound and~\eqref{eq:atom} (at most three atoms of $M$ lie within distance one of the jump), $\E|d_ef(Z_0)-v^{-1/2}f'(Z_0)|=O(n^{-2})$, which contributes $O(n^{-1})$ in total. Then~\eqref{eq:noise} gives $\E[Z_0f(Z_0)]=\E f'(Z_0)+O(n^{-1})$, since $Nq/(dv)=1$. The Stein equation turns this into the bounds on $d_K$ and $d_W$ in~(b).

For~(c), the distribution function of $G$ at an integer $i$ is that of $\bar m+\sqrt vZ$ at $i+\frac12$, so $d_K(M,G)=O(1/n)$ by~(b). If $g$ is the density of $\bar m+\sqrt vZ$, each second difference of the point probabilities of $G$ is a double integral of $g''$ over cells of width one, so $\mathcal S(G)\le\int|g''|=O(v^{-1})=O(n^{-2})$. By an inequality of R\"ollin and Ross \cite[Theorem~2.2(ii)]{RR15},
\[
 \sup_{m\in\mathbb Z}\big|\Prb(M=m)-\Prb(G=m)\big|\le C\,d_K(M,G)^{1/2}\big(\mathcal S(M)+\mathcal S(G)\big)^{1/2},
\]
and \eqref{eq:smooth} gives~(c). Finally $\bar m=N\rho+O(n)$ by~(a) and $v\ge Nq_\rho/(1+\alpha)$, so $\Prb(G=m)\ge2c_K/n$ when $|m-N\rho|\le Kn$, and~(c) gives the lower bound for large $n$. \qed

\subsection{Proof of Proposition~\ref{prop:constants}}\label{sec:proofconstants}
By exchangeability, $\E U=N(n-2)\big(c_1+(\widetilde p-\rho)^2\big)$ and
\[
 \frac{\Var M}{N}=\widetilde p(1-\widetilde p)+2(n-2)c_1+\tbinom{n-2}2c_2 .
\]
Comparing with~\eqref{eq:ustar}, Theorem~\ref{th:edges}(a) and $\Var M=Nq/d+O(n)$ gives~\eqref{eq:covlim}.

For the mean we first refine Lemma~\ref{lem:mean}. Let $A_0=q(\tau-1)$ and $B_0=\gamma q^2$. By~\eqref{eq:covlim}, $\E X_eX_f=A_0/n+O(n^{-2})$ for $e\sim f$. Next, \eqref{eq:r2} and~\eqref{eq:ustar} give $\E R_e^2=2nq\tau+O(1)$. In $\E B_e^2$ and $\E R_eB_e$, terms with two different outside vertices are $O(n^{-2})$ each by Lemma~\ref{lem:four}, and terms with the same outside vertex reduce to a constant plus square-free products of mean $O(1/n)$; the constant is $q^2$ for the square of a path and $0$ for a pair times a path. So $\E B_e^2=nq^2+O(1)$ and $\E R_eB_e=O(1)$. Since $B_e$ does not depend on $Y_e$, for a triangle $\{e,f,g\}$
\[
 (n-2)\,\E X_eX_fX_g=\E[X_eB_e]=\E[\delta^*_eB_e]=\gamma q^2+O(n^{-1/2})
\]
by~\eqref{eq:field}. Expanding $Y_S=\prod_{e\in S}(\rho+X_e)$ for a fixed set $S$ of $r$ pairs with $w_S$ two-stars and $t_S$ triangles, and using Lemma~\ref{lem:four} for all other products,
\[
 \E Y_S=\rho^r+r\rho^{r-1}(\widetilde p-\rho)+\frac{w_SA_0\rho^{r-2}+t_SB_0\rho^{r-3}}{n}+O(n^{-3/2}).
\]
Summing over the images through $e$, with $\ff{(n-2)}{v_i-2}/n^{v_i-2}=1-(\binom{v_i}2-1)/n+O(n^{-2})$, and noting that each two-star of $H_i$ avoids $e_i-2$ of the edges of $H_i$ that can be sent onto $e$, and each triangle avoids $e_i-3$,
\[
 \E F_e=2\Phi'(\rho)(\widetilde p-\rho)+L_0/n+O(n^{-3/2}).
\]
Squaring~\eqref{eq:field} and using the second moments above, $q^2\E F_e^2=(2a_*^2q\tau+\gamma^2q^2)/n+O(n^{-3/2})$. Taking expectations in $\pi_e=\rho+qF_e+\frac12q(1-2\rho)F_e^2+O(|F_e|^3)$, with $\E|F_e|^3=O(n^{-3/2})$ and $2q\Phi'(\rho)=\varphi'(\rho)$, gives
\[
 \widetilde p-\rho=\varphi'(\rho)(\widetilde p-\rho)+\frac{qL_0}{n}+\frac{(1-2\rho)(2a_*^2\tau+\gamma^2q)}{2n}+O(n^{-3/2}),
\]
which is~\eqref{eq:meanlim}. \qed

\begin{remark}\label{rem:qvar}
The same expansions give the fluctuations of the move probabilities: with $h=\varphi'(\rho)$, $k_+=(1-\rho)h-\rho$ and $k_-=(1-\rho)-\rho h$,
\[
 n^2\Var Q_\pm=\frac{2qk_\pm^2}{d}+O(n^{-1/2}).
\]
Indeed $\sum_e\ct{(\delta^*_e)}=h(M-\bar m)+O_s(\sqrt n)$ by the proof of~\eqref{eq:mdrift}, and $\sum_e\ct{(X_e\delta^*_e)}=O_s(\sqrt n)$ because, without identifications or constants, the factor $X_e$ activates both roots and the field pattern adds an active vertex. Expanding $(1-Y_e)\pi_e$ and $Y_e(1-\pi_e)$ gives $N(Q_\pm-q_1)=k_\pm(M-\bar m)+O_s(\sqrt n)$. We use this only in Appendix~\ref{app:numerics}.
\end{remark}

\section{The conditional theorem}\label{sec:swap}

Fix $K>0$ and an integer $m$ with $|m-N\rho|\le Kn$. From now on $p=m/N$, so that $|p-\rho|\le2K/(n-1)$ and Section~\ref{sec:patterns} applies, and $X_e=Y_e-p$. Write $\Prb_m$ and $\E_m$ for the law $\mu(\cdot\mid M=m)$ and its expectation.

\paragraph{Transfer.} If $F=O_s(n^{b})$ under $\mu$, then for every $r\ge1$ and $\eps>0$,
\begin{equation}\label{eq:transfer}
 \norm F_{L^r(\Prb_m)}\le\norm F_s\,\Prb(M=m)^{-1/s}=O_{r,\eps}(n^{b+\eps}),
\end{equation}
by H\"older's inequality and Theorem~\ref{th:edges}, choosing $s\ge r$ with $1/s<\eps$. We prove all estimates under $\mu$ and apply~\eqref{eq:transfer} only at the end, in the proof of Theorem~\ref{th:cclt}; this is the only source of the factor $n^{\eps}$ there.

\subsection{An exchangeable pair on the slice}
From a graph $y$ choose an ordered pair $(e,f)$ uniformly from $E_n\times E_n$. If $y_e=1$ and $y_f=0$, move to $y'=y-e+f$ (delete $e$, insert $f$) with probability $(1-\pi_e(y))\,\pi_f(y^{e0})$; otherwise stay at $y$. This is a heat-bath step down at $e$ followed by a heat-bath step up at $f$, in which every other outcome is replaced by staying. The kernel preserves $M$. For a move $y\to y'$ let $z=y^{e0}=y'^{f0}$ be the common intermediate graph. Its stationary flow is
\[
 \mu(y)\,\frac{1-\pi_e(y)}{N^2}\,\pi_f(z)=\frac{1}{N^2}\,\frac{\mu(y)\mu(z)\mu(y')}{(\mu(y)+\mu(z))(\mu(y')+\mu(z))},
\]
which is symmetric in $y$ and $y'$. So the kernel is reversible for $\mu$ and for every $\Prb_m$, and if $Y\sim\Prb_m$ and $Y'$ is one step from $Y$, the pair $(Y,Y')$ is exchangeable. No mixing bound on the slice is needed. For the two-star model, Fang, Liu and Wang \cite{FLW} study a related chain on the slice, the Kawasaki dynamics, in which the exchange of $e$ and $f$ is accepted by a single heat-bath decision between $y$ and $y'$. Here the two decisions are separate, so that the moments of a move are expressed through the one-pair probabilities $\pi_e$.

At an accepted move, $U$ changes by
\[
 \Delta U=R_f-R_e-\ind\{e\sim f\},
\]
with $R$ evaluated at $y$, because $U=\frac12X^TA_1X$. Let $a_e=Y_e(1-\pi_e)$ and $b_e=(1-Y_e)\pi_e$, and write $\langle x\rangle=N^{-1}\sum_ex_e$, so that $\langle a\rangle=Q_-$ and $\langle b\rangle=Q_+$. Replacing the acceptance probability by $a_eb_f$ costs at most $C_{fe}$, whose average over $(e,f)$ is at most $\alpha/N$, and the indicator $\ind\{e\sim f\}$ has average $O(1/n)$. Since $|R_e|\le2n$, these two simplifications change the first two moments of $\Delta U$ by $O(1/n)$ and $O(1)$, deterministically.

\begin{lemma}[Moments of the swap]\label{lem:swap}
Let $\lambda=2q/(N\tau)$. As functions of the starting graph, under $\mu$,
\begin{align}
 \E[\Delta U\mid Y]&=-\lambda(U-U_*)+O_s(n^{-1}),\label{eq:swap1}\\
 \E[(\Delta U)^2\mid Y]&=2\lambda s_n^2+O_s(\sqrt n),\label{eq:swap2}\\
 \E[|\Delta U|^3\mid Y]&=O_s(n^{3/2}).\label{eq:swap3}
\end{align}
\end{lemma}

\begin{proof}
By~\eqref{eq:qpm}, $\langle a\rangle,\langle b\rangle=q+O_s(n^{-1})$. Moreover $\langle aR\rangle,\langle bR\rangle=O_s(1)$: replace $\pi_e$ by $p$, at cost $O_s(1)$ by~\eqref{eq:field}, and use $\sum_eY_eR_e=2U+2p(n-2)M_p$ and $\sum_eR_e=2(n-2)M_p$. Hence the first moment is
\[
 \langle a\rangle\langle bR\rangle-\langle b\rangle\langle aR\rangle+O(n^{-1})=q\,\langle(b-a)R\rangle+O_s(n^{-1})=\frac qN\,LU+O_s(n^{-1}),
\]
since $b_e-a_e=\pi_e-Y_e=\delta^*_e-X_e$ and $LU=\sum_e(\delta^*_e-X_e)R_e$. Now~\eqref{eq:udrift} gives~\eqref{eq:swap1}, because $2(1-a_*)U-2a_*Nq=2(1-a_*)(U-U_*)$.

For the second moment, expanding $(R_f-R_e)^2$,
\[
 \langle a\rangle\langle bR^2\rangle+\langle b\rangle\langle aR^2\rangle-2\langle aR\rangle\langle bR\rangle+O(1)=q\,\langle(a+b)R^2\rangle+O_s(1).
\]
Replacing $\pi_e$ by $p$ in $a_e+b_e$ costs $O_s(\sqrt n)$ after multiplication by $R_e^2$, and leaves $2q+(1-2p)X_e$. We have $\langle XR^2\rangle=O_s(1)$: in $X_eR_e^2$, the terms whose two pairs have different outside vertices span four vertices together with $e$, so their average is $O_s(n^{-2})$ against $O(n^2)$ terms; terms with the same outside vertex number $O(n)$ and reduce to averages that are $O_s(n^{-1})$. Finally~\eqref{eq:r2} and~\eqref{eq:ustar} give $\langle R^2\rangle=2nq\tau+O_s(\sqrt n)$, so the second moment is $4nq^3\tau+O_s(\sqrt n)=2\lambda s_n^2+O_s(\sqrt n)$. The third moment is at most $C\langle1+|R|^3\rangle=O_s(n^{3/2})$.
\end{proof}

\subsection{An exchangeable-pair bound}
The following form of Stein's method of exchangeable pairs \cite{Ste86,RR97,CGS11} suffices.

\begin{lemma}\label{lem:stein}
Let $(Y,Y')$ be exchangeable with values in a finite set, $Z_1=\zeta(Y)$, $Z_1'=\zeta(Y')$, $J=Z_1'-Z_1$ and $\lambda>0$. For every one-Lipschitz $h$,
\[
 |\E h(Z_1)-\E h(Z)|\le C\Big(\lambda^{-1}\E\big|\E[J\mid Y]+\lambda Z_1\big|+\E\Big|1-\frac{\E[J^2\mid Y]}{2\lambda}\Big|+\lambda^{-1}\E|J|^3\Big).
\]
\end{lemma}

\begin{proof}
Let $f$ solve the Stein equation for $h$, so that $f$ and $f'$ are bounded and $f'$ is Lipschitz, with absolute constants \cite[Chapter~2]{CGS11}. Antisymmetry gives $\E[J(f(Z_1')+f(Z_1))]=0$, hence, with $r=\E[J\mid Y]+\lambda Z_1$,
\[
 \E[Z_1f(Z_1)]=\frac{1}{2\lambda}\E\big[J(f(Z_1')-f(Z_1))\big]+\frac1\lambda\E[rf(Z_1)].
\]
Since $J(f(Z_1')-f(Z_1))=J^2f'(Z_1)+O(|J|^3)$, we obtain
\[
 \E[f'(Z_1)-Z_1f(Z_1)]=\E\Big[f'(Z_1)\Big(1-\frac{\E[J^2\mid Y]}{2\lambda}\Big)\Big]-\frac1\lambda\E[rf(Z_1)]+O\big(\lambda^{-1}\E|J|^3\big).
\]
\end{proof}

\subsection{Proof of Theorem~\ref{th:cclt}}\label{sec:proofcclt}
On the slice $M_p=0$, so $W=N(n-2)p^2+2p(n-2)M_p+U=N(n-2)p^2+U$ and
\[
 Z_1:=\frac{W-m_n}{s_n}=\frac{U-U_*}{s_n},\qquad J=\frac{\Delta U}{s_n}.
\]
Apply Lemma~\ref{lem:stein} under $\Prb_m$ with $\lambda=2q/(N\tau)\asymp n^{-2}$ and $s_n\asymp n^{3/2}$. By Lemma~\ref{lem:swap} and~\eqref{eq:transfer}, the three terms are $n^2\cdot n^{-1+\eps}/n^{3/2}$, $n^{1/2+\eps}/(\lambda s_n^2)$ and $n^2\cdot n^{3/2+\eps}/n^{9/2}$, that is, $O_\eps(n^{-1/2+\eps})$, $O_\eps(n^{-1/2+\eps})$ and $O_\eps(n^{-1+\eps})$, since $\lambda s_n^2=2nq^3\tau$. The constants depend only on $\cK$, $K$ and $\eps$. \qed

\emph{Convergence of the variance.} Let $r=\E[J\mid Y]+\lambda Z_1$ and write $\norm\cdot_2$ for the norm of $L^2(\Prb_m)$. Since $Z_1'=Z_1+J$ has the same law as $Z_1$, we have $0=2\,\E[Z_1J]+\E J^2=-2\lambda\,\E Z_1^2+2\,\E[Z_1r]+\E J^2$, hence
\[
 \big|\E Z_1^2-1\big|\le\lambda^{-1}\norm{Z_1}_2\,\norm r_2+\Big|\frac{\E J^2}{2\lambda}-1\Big|\le C_{K,\eps}\,n^{-1/2+\eps}\big(1+\norm{Z_1}_2\big)
\]
by~\eqref{eq:swap1}, \eqref{eq:swap2} and~\eqref{eq:transfer}. So $\norm{Z_1}_2$ is bounded and $\E Z_1^2=1+O_{K,\eps}(n^{-1/2+\eps})$. By Theorem~\ref{th:cclt}, $|\E Z_1|\le C_{K,\eps}n^{-1/2+\eps}$, and Remark~\ref{rem:cclt}(4) follows.

\subsection{Proofs of the corollaries}\label{sec:proofcor}

\begin{proof}[Proof of Corollary~\ref{cor:degree}]
Since $\sum_jd_j^2=2M+2W$, on the slice $s^2=2(W+m)/n-4m^2/n^2$. Using $2N/n=n-1$ and $U_*=Nq(\tau-1)$,
\[
 \frac{2(m_n+m)}{n}-\frac{4m^2}{n^2}=(n-1)\big[(n-2)p^2+q(\tau-1)+p-(n-1)p^2\big]=(n-1)q\tau,
\]
and $2s_n/n=q\tau\sqrt{2(n-1)}$. This gives the identity, and the conditional statement follows from Theorem~\ref{th:cclt}, since $\sqrt{n-1}\,(s^2/((n-1)q)-\tau)=\sqrt2\,\tau Z_1$.

Unconditionally, $\Prb(|M-N\rho|>Kn)\to0$ as $K\to\infty$, uniformly in $n$, by Theorem~\ref{th:edges}. On the window $\hat q=q$, $\tau(p)-\tau(\rho)=O_K(1/n)$ and $\sqrt n/\sqrt{n-1}=1+O(1/n)$, so averaging the conditional statement over $m$ gives the limit in law. For the estimator note that $\Psi(p)=g(\tau(p))$ with $g(x)=(1-1/x)/(2q)$, and $\widehat\Psi=g(s^2/((n-1)q))$ on the slice. Since $g'(\tau)=1/(2q\tau^2)$ and $s^2/((n-1)q)-\tau=O_P(n^{-1/2})$, the delta method gives the variance $2\tau^2/(4q^2\tau^4)$. The events $\hat q=0$ and $s^2=0$ have probability tending to zero. All these estimates are uniform for $\beta\in\cK$, because $q_\rho$ and $\tau(\rho)$ stay between two positive constants on $\cK$; dividing by the two standard deviations gives the normalized statements.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:test}]
Under the uniform law on the slice, $W$ is a sum of $L$ indicators of two-stars, each with mean $p_2$. Two two-stars coincide ($L$ ordered pairs), share exactly one pair ($N\delta(\delta-1)$ ordered pairs, since a two-star has two pairs and each lies in $\delta-1$ other two-stars), or share no pair; their unions have $2$, $3$ or $4$ pairs. This gives~\eqref{eq:nullvar}. With $p_j=p^j-\binom j2p^{j-1}(1-p)/N+O(N^{-2})$, the terms of order $Nn^2$ cancel, and
\[
 \Var_0W=Lp^2(1-p^2)+N\delta(\delta-1)p^3(1-p)-4Lp^3(1-p)(n-2)+O(n^2)=Lq^2+O(n^2),
\]
since $N\delta(\delta-1)=4L(n-2)-2L$. Hence $(\Var_0W)^{1/2}=\sqrt{Nn}\,q\,(1+\eta_n)$ with $\eta_n=O(1/n)$, and $\E_0W=N(n-2)p^2+O(n)$. Therefore
\[
 Z_W=\frac{s_nZ_1+U_*+O(n)}{\sqrt{Nn}\,q\,(1+\eta_n)}=\frac{\tau Z_1+\Delta_n}{1+\eta_n}+O(n^{-1/2}),
\]
because $U_*/(\sqrt{Nn}\,q)=(\tau-1)\sqrt{N/n}=\Delta_n$. Since $\E_m|Z_1|$ is bounded by Theorem~\ref{th:cclt} and $\Delta_n=O(\sqrt n)$, the remainder $R$ satisfies $\E_m|R|=O(n^{-1/2})$. For the power, compare distribution functions with ramps of width $n^{-1/4}$: the density of $\tau Z$ is bounded, so the error is $O(n^{-1/4}+n^{-1/2+\eps}n^{1/4}+n^{-1/2}n^{1/4})=o(1)$, uniformly in $z$ and $m$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:reduction}]
By~\eqref{eq:affine}, on the slice the energy of the original model equals, up to a constant, the energy of the reduced model~\eqref{eq:reduced}, with the edge coefficient chosen so that $p=m/N$ is the fixed point of the reduced mean-field map. For large $n$ these reduced vectors lie, uniformly over the window, in a compact subset of $\cD$, since the condition $\alpha<1$ is open and does not involve the edge coefficient. Apply Theorem~\ref{th:cclt} to the reduced model, at its own fixed point $p$. Its $\Psi$ differs from that of the original model by $O(1/n)$ at $p$, since $2(m-2)/n^2=p+O(1/n)$, and the two-star contents are $w=1,3,3,2$ for $K_{1,2},K_3,K_{1,3},P_4$ and $w=1$ for $K_{1,2}\sqcup K_2$. This moves $m_n$ by $O(n)$ and $s_n$ by a factor $1+O(1/n)$, which costs $O(n^{-1/2})$ in Wasserstein distance.
\end{proof}

\section{Vanishing perturbations of a ferromagnetic model}\label{sec:vanishing}

This section proves Theorem~\ref{th:vanishing}; the proof ends with the paragraph ``Conclusion'', and the proof of Corollary~\ref{cor:reduced} follows it. In this section $\beta=\beta^{(n)}\to\beta^0$ as in Theorem~\ref{th:vanishing}. We write $\widetilde O$ and $\widetilde O_s$ for $O$ and $O_s$ with an extra factor $(\log n)^{C}$, for a constant $C$ that may change from line to line. All constants depend on the sequence only through bounds that hold for large $n$.

\paragraph{Fixed points.} The maps $\varphi$ of $\beta^{(n)}$ converge to $\varphi_0$ in $C^1[0,1]$. The function $\varphi_0(x)-x$ is positive at $0$, negative at $1$, vanishes only at $\rho_0$, and has derivative $\varphi_0'(\rho_0)-1<0$ there. Hence, for every small interval $I$ around $\rho_0$ and large $n$, $\varphi(x)-x$ has no zero outside $I$ and is strictly decreasing on $I$, so $\varphi$ has a unique fixed point $\rho_n\in I$, and $\rho_n\to\rho_0$.

\paragraph{Envelopes.} Let $J^0_e$ be the local field of $\beta^0$ on the same vertex set, and $D^0_e=\sum_{f\ne e}d_fJ^0_e$. Uniformly in $y$,
\[
 |J_e-J_e^0|\le2\sum_i|\beta_i-\beta_i^0|\,e_i=o(1).
\]
Since $\beta_i^0\ge0$ for $i\ge2$, we have $D_e^0\ge0$, and both $J_e^0$ and $D_e^0$ are nondecreasing in $y$. For a graph $Y^x$ with independent edges of probability $x$,
\[
 \E J_e^0(Y^x)=2\Phi_0(x)+O(1/n),\qquad \E D_e^0(Y^x)=2\Phi_0'(x)+O(1/n).
\] Changing one coordinate changes $J_e^0$ and $D_e^0$ by $O(1/n)$ or $O(1/n^2)$, so Lemma~\ref{lem:lp} for independent edges shows that, for every fixed tolerance and every $A$, they deviate from these means with probability $O(n^{-A})$, uniformly in $e$.

For $\eta>0$ let $l_0=0$, $u_0=1$ and
\[
 l_{j+1}=\max\big(0,\varphi_0(l_j)-\eta\big),\qquad u_{j+1}=\min\big(1,\varphi_0(u_j)+\eta\big).
\]
Since $\varphi_0$ is nondecreasing, $(l_j)$ is nondecreasing and $(u_j)$ nonincreasing. For $\eta=0$ they converge to the unique fixed point $\rho_0$. So for every interval $I$ around $\rho_0$ there are $j_0$ and $\eta>0$ with $l_{j_0},u_{j_0}\in I$.

\paragraph{A sandwich.} Drive all chains by the same sequence of uniform pairs and uniform thresholds. Epoch $j$ lasts $T=\lceil N\log^2n\rceil$ steps. During epoch $j$ we keep an old pair of bounding configurations, refreshed with the constant probabilities $l_j$ and $u_j$, and a new pair, started at the old pair and refreshed with $l_{j+1}$ and $u_{j+1}$. At the end of the epoch the new pair becomes the old one. Initially the old pair consists of the empty and the complete graph. If every coordinate is refreshed in every epoch, which fails with probability at most $N e^{-\log^2n}$ per epoch, then at each time, given the schedule of pairs, each old bounding configuration has independent coordinates with probability $l_j$ or $u_j$, because distinct coordinates were last refreshed with distinct uniforms.

Call a time good if $J^0_e$ and $D_e^0$ at the two old configurations are within a small fixed tolerance of $2\Phi_0$ and $2\Phi_0'$ at $l_j$ and $u_j$, for every $e$. By the envelope estimates and a union bound, all times in the first $j_0+1$ epochs are good except on an event of probability $O(n^{-A})$. If a graph lies between the old pair at a good time, its updated coordinate has probability between $l_{j+1}$ and $u_{j+1}$, by monotonicity of $J^0$ and the uniform $o(1)$ error, provided the tolerance is small compared with $\eta$. By induction over the updates, any chain started between the bounds stays between the new pair, hence between the old pair. This sandwich uses only the monotonicity of the limiting field, not of the dynamics.

\paragraph{Local contraction and a Poincar\'e inequality.} After $j_0$ epochs run one more epoch with the densities $l=l_{j_0}$ and $u=u_{j_0}$ kept fixed; since $l<\varphi_0(l)$ and $u>\varphi_0(u)$, the sandwich persists at good times. Let $\mathcal B$ be the box between the current bounds and $y^+$ its upper end. For $f$ and $y\in\mathcal B$, using $d_fJ^0_e=d_eJ^0_f\ge0$, monotonicity, and the proof of Lemma~\ref{lem:influence} for the coefficient differences,
\[
 \sum_{e\ne f}\sup_{y\in\mathcal B}|d_fJ_e(y)|\le D^0_f(y^+)+4\alpha(\beta-\beta^0)\le2\Phi_0'(\rho_0)+o_I(1)+o(1).
\]
All fields in the box are close to $2\Phi_0(\rho_0)=\logit\rho_0$, where $\sigma'=\rho_0(1-\rho_0)$. Choosing $I$ small and $n$ large, the total influence of one coordinate on the others is at most some $\theta<1$, because $2\rho_0(1-\rho_0)\Phi_0'(\rho_0)=\varphi_0'(\rho_0)<1$. As in the coupling described before Proposition~\ref{prop:poincare}, and by path coupling \cite{BD97}, two coupled chains in the box then contract their expected Hamming distance by the factor $1-(1-\theta)/N$ per step at good times. On bad times we bound the distance by $N$. After the final epoch, a chain started anywhere and a stationary chain therefore disagree with probability $O(n^{-A})$, at time $t=(j_0+1)T=O(N\log^2n)$. Hence $\sup_y|P^tF(y)-\E F|=O(n^{-A})\norm F_\infty$.

If $PF=\xi F$ with $\E F=0$, evaluating at a maximum point of $|F|$ gives $|\xi|^t\le\frac12$ for large $n$. Since $0\le\xi\le1$, we get $\frac12\le1-\xi^t\le t(1-\xi)$, and spectral expansion with~\eqref{eq:dirichlet} gives
\begin{equation}\label{eq:poincarelog}
 \Var F\le\frac{2t}{N}\sum_e\E\big[q_e(d_eF)^2\big]\le C\log^2n\sum_e\E\big[(d_eF)^2\big].
\end{equation}
Lemmas~\ref{lem:lp} and~\ref{lem:chaos} have fixed depth, so they hold with a factor $(\log n)^C$.

\paragraph{Covariances and the mean.} Lemma~\ref{lem:cov} is no longer available, and we replace each of its uses. To factor $Y_e$ off a fixed product, average the other factors over the vertex permutations that fix the endpoints of $e$. By exchangeability this does not change the expectation, and the average $G$ does not depend on $y_e$. Its oscillations are $O(1/n)$ in pairs meeting $e$ and $O(1/n^2)$ otherwise, so $\Var G=\widetilde O(1/n)$ by~\eqref{eq:poincarelog}, and
\[
 |\Cov(Y_e,G)|=|\Cov(\pi_e,G)|\le\sqrt{\Var\pi_e\,\Var G}=\widetilde O(1/n).
\]
The same argument applies to $q_g$ in the proof of Lemma~\ref{lem:four}, since $q_g$ is invariant under the permutations fixing the endpoints of $g$ and has variance $\widetilde O(1/n)$. The sandwich applied to a stationary start shows $\widetilde p\to\rho_0$, and the proof of Lemma~\ref{lem:mean} gives $\widetilde p-\varphi(\widetilde p)=\widetilde O(1/n)$, hence $\widetilde p-\rho_n=\widetilde O(1/n)$ by local strict stability. Since $\beta_i^0\ge0$ for $i\ge2$ and $2w_i\le e_i(e_i-1)$, the limit of $2|a_*|$ at $\rho_n$ is at most $\varphi_0'(\rho_0)<1$, so the contraction in the proof of Lemma~\ref{lem:four} remains strict. The other uses of Lemma~\ref{lem:influence} need only bounded column sums and the orders of individual influences. Consequently Section~\ref{sec:patterns}, with $p=\rho_n$, holds with $\widetilde O$ and $\widetilde O_s$ in place of $O$ and $O_s$.

\paragraph{The mean without logarithms.} A logarithmic loss in $\widetilde p-\rho_n$ would move the centre of the edge count by more than a bounded number of standard deviations, so we remove it. Take $p=\rho_n$. By~\eqref{eq:ustar}, $\E U=O(n^2)$, so adjacent centred pairs have expectation $O(1/n)$ exactly, and $\E R_e^2=O(n)$ by~\eqref{eq:r2}. In $\E B_e^2$ the terms with one outside vertex give at most $n$, and those with two give products on four vertices of size $\widetilde O(n^{-2})$, so $\E B_e^2=O(n)$. The field expansion then gives $\norm{F_e}_2+\norm{\delta^*_e}_2=O(n^{-1/2})$, because the patterns with two free vertices are $\widetilde O(n^{-1})$ in $L^2$. For a triangle on $e$, $\E[X_eB_e]/(n-2)=\E[\delta^*_eB_e]/(n-2)=O(1/n)$. Thus every product of at least two distinct centred variables has expectation $O(1/n)$, and only single variables contribute to $\E J_e$ at order larger than $1/n$. Taylor's formula gives
\[
 \widetilde p-\rho_n=\big(\varphi'(\rho_n)+O(1/n)\big)(\widetilde p-\rho_n)+O(1/n),
\]
and since $\varphi'(\rho_n)\to\varphi_0'(\rho_0)<1$, $\widetilde p-\rho_n=O(1/n)$.

\paragraph{Conclusion.} Section~\ref{sec:edges} now applies with factors $(\log n)^C$: $\Var M\asymp n^2$, the local error is $\widetilde O(n^{-3/2})=o(1/n)$, and the normal centre is within $O(n)$ of $N\rho_n$, so $\Prb(M=m)\ge c_K/n$ for $|m-N\rho_n|\le Kn$. Section~\ref{sec:swap} then applies, and the factors $(\log n)^C$ are absorbed in $n^{\eps}$. Uniformity over the window follows by contradiction: a sequence of windows on which the bound fails would give a single sequence of models, converging to $\beta^0$, that contradicts the estimates above. \qed

\begin{proof}[Proof of Corollary~\ref{cor:reduced}]
For each $m$ in the window choose the edge coefficient of the reduced model so that $p=m/N$ is its fixed point. The reduced vectors converge to the limiting reduced vector uniformly over the window, so Theorem~\ref{th:vanishing} applies to them, uniformly by the same contradiction argument, with $m$ at the centre of the window. As in the proof of Corollary~\ref{cor:reduction}, replacing the reduced $\Psi$ by the original one costs $O(n^{-1/2})$.
\end{proof}

\appendix
\section{Exact enumeration and simulations}\label{app:numerics}

The computations below were carried out with code written for this work; they check the constants and orders and do not enter the proofs. The code and data are archived with this work on Zenodo, \href{https://doi.org/10.5281/zenodo.25934972}{doi:10.5281/zenodo.25934972}. In that code the coefficients are attached to subgraph counts with the opposite sign convention: a coefficient $\beta^{\mathrm{code}}_H$ there equals $-|\mathrm{Aut}\,H|\,\beta_H$ here. In every design the edge coefficient is $\beta_1=\frac12\logit\rho-\sum_{i\ge2}\beta_ie_i\rho^{e_i-1}$, which makes $\rho$ the fixed point.

\begin{table}[ht]
\centering
\begin{tabular}{lrrrrrrrr}
\toprule
Design & $K_{1,2}$ & $K_3$ & $K_{1,3}$ & $P_4$ & $K_{1,2}\sqcup K_2$ & $2K_2$ & $3K_2$ & $\alpha$\\
\midrule
D1 & $0.3$ & $-1/12$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0.55$\\
D2 & $-0.4$ & $0$ & $1/12$ & $-0.05$ & $0$ & $0$ & $0$ & $0.80$\\
D3 & $0.4$ & $0$ & $0$ & $0$ & $0$ & $-0.25$ & $1/12$ & $0.90$\\
D4 & $-0.8$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0.80$\\
D5 & $0.5$ & $0$ & $0$ & $0$ & $0$ & $-1$ & $0$ & $1.50$\\
CX & $-0.095$ & $11/300$ & $-2/75$ & $0.055$ & $-0.065$ & $0.1$ & $-11/480$ & $0.81$\\
\bottomrule
\end{tabular}
\caption{Coefficients of the designs in the convention of~\eqref{eq:model}. D1--D4 and CX lie in $\cD$. D5 lies outside $\cD$, but its reduced vector~\eqref{eq:reduced} has $\beta'_{K_{1,2}}=0.5+4/n$, so Corollary~\ref{cor:reduction} covers it given $M$.}
\label{tab:designs}
\end{table}

\paragraph{Exact enumeration.} For D1 and CX at $\rho=0.3$, D2 and D3 at $\rho=0.5$, and $n=5,6,7$, all $2^N$ graphs were summed with integer subgraph counts. Over the indicators of edges, two-stars and triangles and the total two-star count $W$, the largest ratio of a covariance to the bound of Lemma~\ref{lem:cov}, computed with the exact influence matrix, was $0.9855$, and $0.8012$ over pairs of distinct functions. All spectral gaps of $P$ computed at $n=5,6$ exceed $(1-\alpha)/N$ (the smallest ratio of gap to bound was $1.95$). The identities~\eqref{eq:affine} reproduce the conditional laws on every slice to within $2\cdot10^{-15}$ in total variation.

\paragraph{Simulations.} For each of the designs D1--D5, $\rho\in\{0.3,0.5\}$ and $n\in\{25,50,100,200\}$, two chains of the random-scan Glauber dynamics were run from the empty and the complete graph, and two chains of a swap dynamics on the slice $m=\mathrm{round}(N\rho)$. The largest split $\widehat R$ was $1.003$, and standard errors come from a block bootstrap. Averaging the absolute values over the eight settings of D1--D4 and fitting $\log$ against $\log n$ gives the slopes in Table~\ref{tab:slopes}. Table~\ref{tab:n200} compares the estimates at $n=200$ with Proposition~\ref{prop:constants}.

\begin{table}[ht]
\centering
\begin{tabular}{lrr}
\toprule
Quantity & Slope & Prediction\\
\midrule
Covariance of adjacent edges & $-1.002\pm0.003$ & $-1$\\
Covariance of disjoint edges & $-2.145\pm0.050$ & $-2$\\
$\widetilde p-\rho$ & $-0.996\pm0.012$ & $-1$\\
$\Var Q_+$, $\Var Q_-$ & $-2.014\pm0.009$, $-2.022\pm0.008$ & $-2$\\
Kolmogorov distance of $(W-m_n)/s_n$ given $M$ & $-0.477\pm0.021$ & ---\\
\bottomrule
\end{tabular}
\caption{Fitted log--log slopes over $n=25,\dots,200$ for D1--D4, with one bootstrap standard error. Theorem~\ref{th:cclt} bounds the Wasserstein distance; the Kolmogorov distance fell from $0.152$ to $0.056$. For D5 its slope was $-0.482\pm0.056$.}
\label{tab:slopes}
\end{table}

\begin{table}[ht]
\centering
\begin{tabular}{llrrr}
\toprule
Design & $\rho$ & $nc_1$ & $n^2c_2$ & $n(\widetilde p-\rho)$\\
\midrule
D1 & 0.3 & $0.0215\pm0.0004$ / $0.0219$ & $-0.015\pm0.013$ / $0.010$ & $-0.163\pm0.017$ / $-0.161$\\
D1 & 0.5 & $0.0236\pm0.0005$ / $0.0240$ & $0.006\pm0.014$ / $0.010$ & $-0.286\pm0.021$ / $-0.292$\\
D2 & 0.3 & $-0.0270\pm0.0003$ / $-0.0272$ & $0.003\pm0.011$ / $0.009$ & $0.136\pm0.013$ / $0.144$\\
D2 & 0.5 & $-0.0351\pm0.0003$ / $-0.0349$ & $0.014\pm0.009$ / $0.010$ & $0.226\pm0.014$ / $0.248$\\
D3 & 0.3 & $0.0422\pm0.0004$ / $0.0424$ & $-0.047\pm0.010$ / $-0.072$ & $-0.033\pm0.017$ / $-0.007$\\
D3 & 0.5 & $0.0613\pm0.0008$ / $0.0625$ & $-0.070\pm0.018$ / $-0.060$ & $-0.274\pm0.021$ / $-0.293$\\
D4 & 0.3 & $-0.0535\pm0.0002$ / $-0.0528$ & $0.043\pm0.006$ / $0.042$ & $0.259\pm0.008$ / $0.261$\\
D4 & 0.5 & $-0.0713\pm0.0003$ / $-0.0714$ & $0.069\pm0.007$ / $0.063$ & $0.443\pm0.009$ / $0.444$\\
\bottomrule
\end{tabular}
\caption{Estimates at $n=200$ (with one bootstrap standard error) against the limits of Proposition~\ref{prop:constants}, written as estimate / limit.}
\label{tab:n200}
\end{table}

All $32$ adjacent covariances estimated for D1--D4 have the predicted sign. The disjoint covariances are of order $n^{-2}$ and their estimates are noisy. At $n=200$ the scaled variances $n^2\Var Q_\pm$ for D1--D4 differ from the limits of Remark~\ref{rem:qvar} by $0.004$ and $0.005$ on average. Given $M$, the mean of $(W-m_n)/s_n$ moved from $-0.25$ to $-0.10$ and its standard deviation from $0.89$ to $0.99$ between $n=25$ and $n=200$, averaged over D1--D4. Each edge-count histogram was compared with the rounded normal law that has its own sample mean and standard deviation. At $n=200$ the largest point-probability error, averaged over the eight settings of D1--D4, was $0.0033$, the same as for independent samples of the same size from a rounded normal law, treated in the same way. Resolving the rate $n^{-3/2}$ of Theorem~\ref{th:edges}(c) would need far more samples.

\section*{Acknowledgments and AI-use declaration}
Claude (Anthropic) is gratefully acknowledged as the mathematical interlocutor, especially for checking the proofs, and for the simulation shown in Figure~\ref{fig:degrees}. Codex, OpenAI's coding agent, developed accurate arguments and wrote and ran the exact computations and simulations of Appendix~\ref{app:numerics}. The author originated the research question (from \cite{R26}), directed the investigation and retains full responsibility for the content of this work and for any remaining errors.

\end{document}